\documentclass[11pt]{amsart}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={Small-image isometric embeddings of parallelizable and stably parallelizable Riemannian manifolds}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sym}{\odot}
\newcommand{\av}{\operatorname{av}}
\newcommand{\Cb}{C_b}
\newcommand{\triv}[1]{\underline{\R}^{#1}}
\newcommand{\T}{\mathsf T}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Cross}{Cross}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Gr}{Gr}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{setup}[thm]{Setup}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\crefname{mainthm}{Theorem}{Theorems}
\crefname{maincor}{Corollary}{Corollaries}
\crefname{setup}{Setup}{Setups}
\crefname{notation}{Notation}{Notations}
\crefname{thm}{Theorem}{Theorems}
\crefname{lem}{Lemma}{Lemmas}
\crefname{prop}{Proposition}{Propositions}
\crefname{cor}{Corollary}{Corollaries}
\crefname{defn}{Definition}{Definitions}
\crefname{rem}{Remark}{Remarks}

\title[Isometric embeddings]{Isometric embeddings of parallelizable and stably parallelizable Riemannian manifolds}
\author{Wenchang Yang}
\address{Tsinghua University, Beijing, China}
\author{Yi Wang}
\address{Tsinghua University, Beijing, China}
\date{}

\begin{document}

\begin{abstract}
	Let $s_n=n(n+1)/2$. We prove that every smooth parallelizable Riemannian $n$-manifold, $n\ge 3$, admits a smooth isometric embedding into $\mathbb{R}^{s_n+1}$ whose image lies in an arbitrarily small ball. For closed stably parallelizable manifolds, each of whose connected components has vanishing Euler characteristic, we obtain small-image isometric embeddings into $\mathbb{R}^{s_n+5}$. The proof combines explicit partial isometries along commuting Hopf flows, an iterative scheme for exact metric correction using oscillatory perturbations constructed from the second fundamental form, and a transversality argument for metric-preserving perturbations.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Background}
A smooth map $F\colon M\to\R^N$ induces the symmetric tensor
$F^*\delta$, where $\delta$ is the Euclidean metric; in local coordinates
\begin{equation}\label{eq:intro-metric}
 (F^*\delta)_{ij}=\ip{\partial_iF}{\partial_jF}.
\end{equation}
The isometric embedding problem asks for $F$ with $F^*\delta=g$ for a
prescribed Riemannian metric $g$. Throughout we write
\[
 s_n=\frac{n(n+1)}2,\qquad q_n=s_{n-1}=\frac{n(n-1)}2 .
\]
The system \eqref{eq:intro-metric} consists of $s_n$ equations, so
$N=s_n$ is the determined dimension. By the Cartan--Janet theorem
\cite{Janet26,Cartan27}, real-analytic metrics are locally induced by
analytic embeddings into $\R^{s_n}$. Globally, Nash
\cite[Theorem~2]{Nash56} showed that every closed Riemannian
$n$-manifold embeds isometrically into an arbitrarily small ball of
$\R^{n(3n+11)/2}$. Nash's argument perturbs \emph{free} maps, i.e.\ maps
whose first and second derivatives are linearly independent; this
already requires $N\ge s_n+n$. G\"unther \cite{Gunther1991} (see also
\cite{Yang1998Gunther}) recast the perturbation step as a contraction
and obtained the dimension
\[
 N=\max\Bigl\{\frac{n(n+5)}2,\frac{n(n+3)}2+5\Bigr\}=s_n+\max\{2n,\,n+5\}.
\]

In this paper we show that, for manifolds with trivial tangent bundle,
one extra dimension beyond the determined case suffices.

\subsection{Main results}
Manifolds are smooth, Hausdorff and second countable, and have no
boundary unless stated otherwise; a closed manifold is compact without
boundary. Write $\triv j$ for the trivial real vector bundle of rank $j$
and $B_r(p)$ for the open Euclidean ball.

An immersion $F\colon M\to\R^N$ is \emph{phase regular} if at every
point $x$ there is a tangent hyperplane $P\subset T_xM$ such that the
normal second fundamental form of $F$ is injective on $\Sym^2P$; see
\cref{defn:phase}.

\begin{mainthm}\label{thm:A}
Let $M$ be a parallelizable $n$-manifold, $n\ge 3$, possibly
noncompact, disconnected, or with smooth boundary, and let $g$ be a
smooth Riemannian metric on $M$, smooth up to the boundary. For every
$p\in\R^{s_n+1}$ and $r>0$ there is a smooth phase-regular embedding
\[
 F\colon M\longrightarrow\R^{s_n+1},\qquad F^*\delta=g,\qquad
 F(M)\subset B_r(p).
\]
If $M$ is noncompact and has no boundary, $F$ can moreover be chosen so
that $F(x)\ne p$ for all $x$, $F(x)\to p$ as $x$ leaves every compact
set, and $F$ is a proper embedding into $\R^{s_n+1}\setminus\{p\}$.
\end{mainthm}

For instance, every closed orientable $3$-manifold is parallelizable
(Stiefel \cite{Stiefel1935}; see also \cite{Kirby1989}), so every closed
orientable Riemannian $3$-manifold embeds isometrically into an
arbitrarily small ball of $\R^7$. Products $S^1\times N$ with $N$ stably
parallelizable, and all Lie groups, are further examples.

For tangent bundles that are only stably trivial we obtain:

\begin{mainthm}\label{thm:B}
Let $M$ be a closed $n$-manifold, $n\ge3$, with
$TM\oplus\triv k\cong\triv{n+k}$ for some $k\ge0$, and assume that
every component of $M$ has Euler characteristic zero. Then every smooth
Riemannian metric on $M$ is induced by a smooth phase-regular embedding
into an arbitrarily small ball of $\R^{s_n+5}$.
\end{mainthm}

For example, the spheres $S^{2m+1}$, $m\ge1$, and the products
$S^{2m+1}\times N$ with $N$ closed and stably parallelizable satisfy the
hypotheses of \cref{thm:B}. On manifolds all of whose components are
noncompact, stable triviality of the tangent bundle already implies
triviality (\cref{prop:open-cancellation}), so \cref{thm:A} applies:

\begin{maincor}\label{cor:C}
Let $M$ be an $n$-manifold without boundary, $n\ge3$, all of whose
components are noncompact, and suppose $TM\oplus\triv k\cong\triv{n+k}$
for some $k\ge 0$. Then the conclusions of \cref{thm:A}, including the
properness statement, hold for every smooth Riemannian metric on $M$.
\end{maincor}

No completeness, finite topology, or bounded geometry is assumed in the
noncompact case.

\subsection{Phase regularity}
Let $F$ be an immersion and $x\in M$. The normal second fundamental
form is a linear map $B_F(x)\colon\Sym^2T_xM\to\nu_x$ into the normal
space, of dimension $N-n$. A nonzero covector $\xi$ is \emph{good} if
$B_F(x)$ is injective on $\Sym^2\ker\xi$, a space of dimension $q_n$.
A good covector can exist only if $N\ge s_n$, and when it exists, the
space of \emph{admissible normals}
\[
 E_\xi=\nu_x\ominus B_F(x)\bigl(\Sym^2\ker\xi\bigr)
\]
has dimension $N-s_n$. In the dimension $N=s_n+1$ of \cref{thm:A},
$E_\xi$ is a line. Freeness, by contrast, is the injectivity of $B_F$
on all of $\Sym^2T_xM$, which needs $N\ge s_n+n$.

Admissible normals are what make metric correction possible. Let
$\psi$ be a local function with $\dd\psi$ good, let $\nu\in E_{\dd\psi}$
be a unit normal field, and add the oscillation
$U=\tau\delta b\,\nu\cos(\psi/\tau)$ with $0<\delta\le\tau\ll1$. The
quadratic part of the change of metric has mean
$\tfrac12\delta^2b^2\,\dd\psi^2$, which is the increment we want. The
linear part, $-2\ip{B_F}{U}$ to leading order, vanishes on
$\ker\dd\psi\times\ker\dd\psi$ precisely because $\nu$ is admissible. The
components that do involve the direction $\dd\psi$ are absorbed by
tangential corrections, because conjugation by $e^{\ii\psi/\tau}$ turns
the operator $u\mapsto\dd\psi\sym u$ into a dominant term of size
$\tau^{-1}$; a finite Neumann series cancels them to any prescribed order
in $\tau$ divided by the scale of the data. Iterating such explicit
increments, with smoothing, produces exact solutions. The method needs
$E_\xi\ne0$, hence $N\ge s_n+1$.

\subsection{Strategy}
The proof of \cref{thm:A} for closed $M$ has four steps.

\smallskip\noindent\emph{Step 1: model partial isometries}
(\cref{sec:model}). On a product $X=\prod_{i=1}^nS^{2C-1}$ of Hopf
spheres with commuting period-one Hopf fields $Y_1,\dots,Y_n$, we
construct maps $S_k\colon X\to\R^{s_n+1}$, $k\to\infty$, with
\[
 \ip{Y_iS_k}{Y_jS_k}=\delta_{ij}+O(k^{-\infty}),\qquad
 \norm{S_k}_{C^j}\lesssim k^{\max(j-1,0)},
\]
whose normal second form along $\Sym^2\spanop(Y_1,\dots,Y_{n-1})$ has
smallest singular value $\gtrsim k^{-1/2}$. They are obtained from explicit
curves on Hopf spheres, matrix-valued primitives with vanishing mean,
formal power-series corrections, a normal collar, and a final wrapping
along the last factor.

\smallskip\noindent\emph{Step 2: exact metric correction}
(\cref{sec:correction}). If an immersion into $\R^N$, $N\ge s_n+1$,
has uniformly elliptic induced metric, $C^{119}$ norm $O(\epsilon^{-A})$ and
phase margin $\gtrsim\epsilon^\kappa$, then for small $\epsilon$ every metric within $O(\epsilon^{K})$ of its induced metric in $C^{117}$, with
$K=K(A,\kappa,b)$, is realized exactly by a $C^2$-perturbation of size
$\epsilon^b$. All estimates are uniform over atlases of bounded overlap,
with no dependence on the number of charts.

\smallskip\noindent\emph{Step 3: local phases} (\cref{sec:immersion}).
Given an orthonormal coframe $\alpha_1,\dots,\alpha_n$ of $(M,g)$, we
build maps $z_\ell\colon M\to S^{2C-1}$ which near each point of a fine
net look like $e^{2\pi\ii T\lambda(x)}$ with $\dd\lambda\approx\alpha_\ell$,
glued by a colouring argument. Then $S_k(z_1,\dots,z_n)$ has induced
metric $T^2g$ up to a polynomially small error; Step~2 makes it exact,
and division by $T$ gives a phase-regular isometric immersion into a
small ball. The coframe need not be closed.

\smallskip\noindent\emph{Step 4: separation of points}
(\cref{sec:embedding}). Exact-metric perturbations with prescribed first
variations of values and second forms (\emph{probes}) are produced by the
iteration of Step~2. A dimension estimate for spaces of quadratic forms
shows that at least $n+1$ admissible normal value directions exist,
except along a rank stratum and an exceptional locus of second forms,
which are removed by adding their defining equations. Sard's theorem and
a Baire argument then give an embedding with the same metric.

\smallskip
For \cref{thm:B} (\cref{sec:stable}), a nonvanishing vector field splits
$TM=H\oplus\triv1$ with $H\oplus\Sym^2H$ trivial; the model map of Step~1
is replaced by a partially free map produced from this bundle data by an
h-principle for open ample relations and by G\"unther-type local metric
additions, which cost the four extra dimensions. For noncompact
manifolds (\cref{sec:noncompact}), a conformal change $h=a^{-2}g$ to
bounded geometry (M\"uller--Nardmann) and the weighted derivative
$\dd+\dd\log a$ make every estimate uniform; the decay $a\to0$ gives
properness.

\subsection{Organization}
\Cref{sec:prelim} fixes notation for second forms, partial geometry,
Hopf actions and uniform atlases. \Cref{sec:model,sec:correction,sec:immersion,sec:embedding}
carry out Steps 1--4 and prove \cref{thm:A} for closed manifolds.
\Cref{sec:stable} proves \cref{thm:B}, and \cref{sec:noncompact} treats
noncompact manifolds and boundary, completing \cref{thm:A} and
\cref{cor:C}.
\section{Preliminaries}\label{sec:prelim}

\subsection{Second forms and phase regularity}
For a map $F\colon M\to\R^N$ we write $\gamma(F)=F^*\delta$. If $F$ is
an immersion, $\Pi_F$ denotes the orthogonal projection of $\R^N$ onto
the normal space $\nu_F=\dd F(TM)^\perp$; in coordinates
$\Pi_F=I-\dd F\,\gamma(F)^{-1}\dd F^{\T}$.

\begin{defn}[Second form, phase regularity]\label{defn:phase}
The \emph{normal second form} of an immersion $F$ is
$B_F(v,w)=\Pi_F\bigl(\nabla^2F(v,w)\bigr)$, where $\nabla$ is any
torsion-free connection on $TM$; changing $\nabla$ adds a tangent vector
to $\nabla^2F$, so $B_F$ is well defined, and in coordinates
$B_{ij}=\Pi_F\partial_i\partial_jF$. We regard $B_F(x)$ as a linear map
$\Sym^2T_xM\to\nu_x$.
\begin{enumerate}[label=(\roman*)]
\item A nonzero $\xi\in T^*_xM$ is \emph{good} for $F$ if
$B_F(x)|_{\Sym^2\ker\xi}$ is injective. The immersion is \emph{phase
regular} if every point has a good covector.
\item For a good $\xi$, the space of \emph{admissible normals} is
$E_\xi=E_\xi(F,x)=\nu_x\cap B_F(x)(\Sym^2\ker\xi)^\perp$; it has
dimension $N-s_n$.
\item Given an auxiliary norm on $TM$, the \emph{phase margin} is
\[
 \mu(F,x)=\max_{\abs\xi=1}\sigma_{\min}\bigl(B_F(x)|_{\Sym^2\ker\xi}\bigr),
\]
where $\sigma_{\min}$ is the smallest singular value.
\end{enumerate}
\end{defn}

If $\gamma(F)=h$, the Gauss formula identifies $B_F$ with the full
Hessian of $F$ for the Levi-Civita connection of $h$:
\begin{equation}\label{eq:gauss}
 B_{ij}=\partial_i\partial_jF-\Gamma(h)^k_{ij}\partial_kF .
\end{equation}

\begin{lem}[Stability of second forms]\label{lem:projector}
Let $F$ be an immersion of a coordinate ball with $cI\le\gamma(F)$ and
$\norm{F}_{C^2}\le C$. There are $\rho,C'>0$, depending only on $c,C,N$,
such that $\norm{V}_{C^1}\le\rho$ implies that $F+V$ is an immersion and
\[
 \abs{B_{F+V}-B_F}\le C'\bigl(\norm V_{C^2}+\norm V_{C^1}\norm F_{C^2}\bigr).
\]
In particular good covectors, phase regularity, and lower bounds on the
phase margin persist under $C^2$-small perturbations, with explicit
loss.
\end{lem}

\begin{proof}
The formula $\Pi=I-\dd F\gamma^{-1}\dd F^\T$ shows
$\abs{\Pi_{F+V}-\Pi_F}\le C'\norm{V}_{C^1}$ once $\gamma(F+V)\ge cI/2$.
Write
$B_{F+V}-B_F=\Pi_{F+V}\partial^2V+(\Pi_{F+V}-\Pi_F)\partial^2F$.
\end{proof}

\begin{rem}[Dimensions]\label{rem:dimension}
A good covector forces $N-n\ge q_n$, that is $N\ge s_n$. The constructions
of this paper add oscillations along admissible normals, so they need
$N\ge s_n+1$. In the dimension $N=s_n+1$, a good covector $\xi$ determines
the admissible normal line $E_\xi$, and $B_F(x)$ has rank $q_n$ or
$q_n+1$.
\end{rem}

\subsection{Partial geometry}\label{sec:partial}
Let $D\subset TX$ be an integrable distribution of rank $m$. A
\emph{flat structure} on $D$ is a covering of $X$ by open sets carrying
frames $(Y_1,\dots,Y_m)$ of $D$ by commuting vector fields, such that
on overlaps the transition matrices are constant along the leaves of
$D$. A partial metric $h_D$ is \emph{flat} if these frames can be chosen
$h_D$-orthonormal.

\begin{defn}[Partial jets]\label{defn:partial}
Let $D$ carry a flat structure and let $H\colon X\to\R^N$ be smooth.
\begin{enumerate}[label=(\roman*)]
\item The \emph{partial metric} is $\gamma_D(H)=(\dd H|_D)^*\delta$,
so $\gamma_D(H)_{\alpha\beta}=\ip{Y_\alpha H}{Y_\beta H}$.
\item The \emph{partial Hessian} $\nabla^2_DH\in\Gamma(\Sym^2D^*\otimes\R^N)$
is $\nabla^2_DH(Y_\alpha,Y_\beta)=Y_\alpha Y_\beta H$; this is
independent of the flat frame since transition matrices are constant
along leaves.
\item The \emph{partial jet} is the bundle map
\[
 J_D(H)\colon D\oplus\Sym^2D\to X\times\R^N,\qquad
 (v,A)\mapsto \dd H(v)+\nabla^2_DH(A).
\]
$H$ is \emph{$D$-free} if $J_D(H)$ is injective. Its adjoint
$T_H\colon\R^N\to D^*\oplus\Sym^2D^*$ is the \emph{pairing map}; given a
partial metric, $C_H=J_D(H)(J_D(H)^*J_D(H))^{-1}$ is the minimum-norm
right inverse of $T_H$.
\item If $\gamma_D(H)>0$, the \emph{partial normal second form} is
$B^D_H=\Pi^D_H\nabla^2_DH$, where $\Pi^D_H$ is the orthogonal projection
off $\dd H(D)$.
\end{enumerate}
\end{defn}

Freeness does not depend on the choice of torsion-free partial
connection: another choice adds a $\dd H(D)$-valued term to the Hessian.
If $\gamma_D(H)$ is constant in a flat orthonormal frame, then
$\ip{Y_\alpha Y_\beta H}{Y_\gamma H}=0$: the coefficients are symmetric
in $(\alpha,\beta)$ and, by differentiating the constant Gram matrix,
antisymmetric in $(\beta,\gamma)$, hence zero.

The main example is the following.

\begin{defn}[Coefficient distributions]\label{defn:coefficient}
Let $Z=\prod_{\ell=1}^pS^{2C_\ell-1}$ carry the Hopf actions of
\cref{sec:hopf}, with commuting generators $X_1,\dots,X_p$. For a
manifold $B$ and a subbundle $W\subset B\times\R^p$ of rank $m$, the
\emph{coefficient distribution} on $B\times Z$ is
\[
 D_W=\Bigl\{Y_w=\sum_{\ell=1}^pw_\ell X_\ell\ :\ w\in W_b\Bigr\},
 \qquad h_W(Y_w,Y_{w'})=\ip{w}{w'} .
\]
\end{defn}

For a local orthonormal frame $(w_\alpha)$ of $W$, the fields
$Y_{w_\alpha}$ commute, because their coefficients depend only on $b$
and the $X_\ell$ commute and are tangent to $Z$. Their transition
matrices depend only on $b$. Hence $D_W$ is integrable, it carries a
canonical flat structure, and the \emph{coefficient metric} $h_W$ is
flat. When $W=B\times\R^p$ we recover the span of all Hopf generators.

\subsection{Hopf actions, averages and primitives}\label{sec:hopf}
On $S^{2C-1}\subset\C^C$ we use the period-one circle action
$R_tz=e^{2\pi\ii t}z$ with generator $X$, and on products the
corresponding commuting actions. For a smooth function $h$ (scalar,
vector or matrix valued) put
\[
 \av(h)(z)=\int_0^1h(R_tz)\,\dd t,\qquad
 I_Xh(z)=\int_0^1t\,h(R_tz)\,\dd t .
\]

\begin{lem}\label{lem:primitive}
$\av(h)$ is $R$-invariant, and $X\av(h)=0$. If $\av(h)=0$, then
$XI_Xh=h$ and $\av(I_Xh)=0$, and $I_Xh$ is the unique primitive of $h$
along $X$ with zero mean. Consequently, if $\Phi$ commutes with the
action and $\av(h)=0$, then $I_X(h\circ\Phi)=(I_Xh)\circ\Phi$; in
particular, if $h\circ R_{1/2}=\pm h$ then $I_Xh\circ R_{1/2}=\pm I_Xh$.
These operations are smooth, continuous in every $C^j$ norm, and
commute with derivatives in parameters on which the action does not
depend.
\end{lem}

\begin{proof}
Along an orbit, $XI_Xh=\int_0^1t\,\partial_t[h(R_tz)]\,\dd t
=h(z)-\av(h)(z)$ by parts, and
$\av(I_Xh)=\int_0^1t\,\av(h)\,\dd t=0$. Two primitives differ by an
invariant function, which equals its own mean. The equivariance
statements follow from uniqueness.
\end{proof}

We repeatedly use the antipodal map $z\mapsto-z=R_{1/2}z$; a function
is \emph{even} or \emph{odd} if it is invariant or anti-invariant under
it. The mean of an odd function vanishes.

\subsection{Uniform atlases and weighted norms}\label{sec:atlas}

\begin{setup}[Uniform atlases]\label{setup:uniform}
A \emph{uniform atlas} on an $n$-manifold is a finite or countable,
locally finite family of charts $\phi_i\colon\widehat U_i\to B_3(0)\subset\R^n$
whose cores $\phi_i^{-1}(B_1(0))$ cover the manifold, such that each
$\widehat U_i$ meets at most $\Lambda$ others and all transition maps
satisfy uniform bounds at every order. The $C^j$ norm of a map or tensor
is the supremum over charts of its coordinate $C^j$ norm on $B_3(0)$;
ellipticity $cI\le\gamma\le CI$ and singular values refer to coordinate
norms. When the atlas is countable we only consider maps and tensors all
of whose $C^j$ norms are finite. A compact parameter space is included by
using product charts and full derivative norms in source and parameter;
only source derivatives enter metrics and second forms.
\end{setup}

All constants below depend on the atlas only through $n$, $N$, $\Lambda$
and the transition bounds, never on the number of charts. For $0<a\le1$
and integers $m\ge0$ we use the weighted norms
\[
 \abs{u}_{m,a}=\sum_{j=0}^ma^j\norm{u}_{C^j},\qquad
 \abs{u}^{(2)}_{m,a}=\sum_{j=0}^ma^j\norm{u}_{C^{j+2}} .
\]
A function oscillating at frequency $a^{-1}$ with slowly varying
amplitude has $\abs{\cdot}_{m,a}$ comparable to its supremum, which is why
these norms are adapted to the oscillatory constructions.

A family $e_\epsilon$ depending smoothly on $\epsilon$ near $0$ is
\emph{flat at $\epsilon=0$} if $\norm{e_\epsilon}_{C^j}=O(\abs\epsilon^R)$ for
every $j$ and every $R$.
\section{Model partial isometries on products of Hopf spheres}\label{sec:model}

In this section all distributions are spanned by Hopf generators, with
the flat structure of \cref{defn:coefficient}. The goal is
\cref{cor:model}: approximately isometric maps of
$\prod_{i=1}^nS^{2C_i-1}$, along the Hopf generators, into $\R^{s_n+1}$.

\subsection{Curves on Hopf spheres}

\begin{lem}[Orbit reparametrization]\label{lem:reparam}
Let $a>0$ be smooth on $S^{2C-1}$, put $L=\av(a)$, $h=I_X(a/L-1)$ and
$\Phi(z)=R_{h(z)}z$. Then $\Phi$ is a diffeomorphism mapping each orbit
onto itself. If $p$ is smooth with $\abs{Xp}=a$, then
$\widetilde p=(p\circ\Phi^{-1})/L$ satisfies $\abs{X\widetilde p}=1$, and
at corresponding points $\spanop(X\widetilde p,X^2\widetilde p)=\spanop(Xp,X^2p)$.
If $a$ is even, $\Phi$ commutes with $z\mapsto-z$.
\end{lem}

\begin{proof}
On the orbit $t\mapsto R_tz_0$ the map $\Phi$ is $t\mapsto\phi(t)=t+h(R_tz_0)$,
with $\phi'=1+Xh=a/L>0$ and $\phi(t+1)=\phi(t)+1$; so it is a
diffeomorphism of the orbit. Since $\dd\Phi(X)=(a/L)X$ and $\dd\Phi$
induces the differential of $R_{h(z)}$ transversally to the orbits,
$\dd\Phi$ is invertible, and $\Phi$ is a bijective local diffeomorphism.
Differentiating $\widetilde p(R_{\phi(t)}z_0)=p(R_tz_0)/L$ gives
$\phi'\,X\widetilde p=Xp/L$, hence $\abs{X\widetilde p}=1$, and a second
derivative gives the statement about spans. If $a$ is even, so is $h$
(\cref{lem:primitive}), and $\Phi(-z)=R_{h(z)}(-z)=-\Phi(z)$.
\end{proof}

\begin{lem}[Curves on Hopf spheres]\label{lem:curves}
Let $C\ge1$.
\begin{enumerate}[label=(\alph*)]
\item There is a smooth $f\colon S^{2C-1}\to\R^2$ with
\[
 \abs{Xf}=1,\qquad f(-z)=\diag(1,-1)f(z),\qquad
 \av\bigl(f_1Xf_2-f_2Xf_1\bigr)=0 .
\]
\item There is a smooth $c\colon S^{2C-1}\to\R^3$ with $\abs{Xc}=1$ such
that $Xc$ and $X^2c$ are linearly independent everywhere. Then
$b=Xc\times X^2c/\abs{Xc\times X^2c}$ is a smooth unit field perpendicular
to $Xc$ and $X^2c$.
\end{enumerate}
\end{lem}

\begin{proof}
(a) Let $k_j=2j-1$ and $u(z)=\sum_{j=1}^C\operatorname{Re}(z_j^{k_j})$.
Along an orbit $u$ is a trigonometric polynomial with distinct
frequencies $k_j$, so
\[
 A=\av\bigl((Xu)^2\bigr)=2\pi^2\sum_{j=1}^Ck_j^2\abs{z_j}^{2k_j}>0 ,
\]
and $A$ is invariant. Put $v=u/\sqrt A$ and $q=Xv$, so $\av(q^2)=1$, and
\[
 p=\bigl(I_X(1-q^2),\,v\bigr),\qquad Xp=(1-q^2,\,q),\qquad
 \abs{Xp}^2=\bigl(q^2-\tfrac12\bigr)^2+\tfrac34 .
\]
Since the $k_j$ are odd, $v$ and $q$ are odd, so $p_1$ is even and $p_2$
is odd. Apply \cref{lem:reparam} with $a=\abs{Xp}$, which is even, and
put $f=\widetilde p$. Then $\abs{Xf}=1$; the antipodal map commutes with
$\Phi$, so $f(-z)=\diag(1,-1)f(z)$. The integrand $f_1Xf_2-f_2Xf_1$ is
odd, so its mean vanishes.

(b) Let $w=Xf$ and $c_0=(f,\abs f^2/2)$. Then
\[
 Xc_0=\bigl(w,\ip fw\bigr),\qquad X^2c_0=\bigl(Xw,\,1+\ip f{Xw}\bigr),
\]
using $\abs w=1$. If $Xw\ne0$, the planar parts $w\perp Xw$ are
independent; if $Xw=0$, the second vector is $(0,1)$ while $w\neq0$.
Hence $Xc_0,X^2c_0$ are independent everywhere. \Cref{lem:reparam},
applied with $a=\abs{Xc_0}$, gives $c$.
\end{proof}

\begin{lem}[Partial immersions]\label{lem:partial-immersion}
For $X_m=\prod_{i=1}^mS^{2C_i-1}$ with Hopf generators $Y_1,\dots,Y_m$,
there is a smooth $A_m\colon X_m\to\R^{m+1}$ such that
$Y_1A_m,\dots,Y_mA_m$ are linearly independent everywhere.
\end{lem}

\begin{proof}
For $m=1$ take $f$ from \cref{lem:curves}(a). Given $A_m$, let $\nu_m$ be
the unit normal in $\R^{m+1}$ to $Y_1A_m,\dots,Y_mA_m$ (the normalized
generalized cross product). With $(a,b)=f$ on the new factor, set
\[
 A_{m+1}(x,z)=\bigl(A_m(x)+\epsilon a(z)\nu_m(x),\ \epsilon b(z)\bigr).
\]
The old columns are $(Y_iA_m+\epsilon aY_i\nu_m,0)$ and the new one is
$\epsilon\bigl((Xa)\nu_m,Xb\bigr)$, of length $\epsilon$. They are orthogonal,
since $\ip{Y_iA_m}{\nu_m}=\ip{Y_i\nu_m}{\nu_m}=0$. By compactness the
old columns remain independent for small $\epsilon>0$.
\end{proof}

\subsection{Matrix primitives}
The next proposition provides the displacement used in the inductive
step of \cref{thm:free-families}. Its essential property is that the
mixed metric terms it creates have zero mean along the new orbit.

\begin{lem}[Uniform oscillatory decay]\label{lem:decay}
Let $\eta(z)=\sum_{j=1}^C\operatorname{Re}(z_j^{2j-1})$ on $S^{2C-1}$.
For every smooth function $a$ there is $C_a$ with
\[
 \norm{\av(a\,e^{\ii T\eta})}_{C^0}\le C_aT^{-1/(2C)}\qquad(T\ge1).
\]
\end{lem}

\begin{proof}
Along an orbit, $\partial_t^j\eta(R_tz)=\sum_{l=1}^C\operatorname{Re}\bigl((2\pi\ii k_l)^jz_l^{k_l}e^{2\pi\ii k_lt}\bigr)$
with $k_l=2l-1$. If these vanished for $j=1,\dots,2C$ at some $t$, then,
writing the real parts as sums over the $2C$ distinct nonzero nodes
$\pm2\pi\ii k_l$, the invertibility of the Vandermonde matrix would force
all $z_l=0$. By compactness there is $c>0$ with
$\max_{1\le j\le2C}\abs{X^j\eta}\ge c$ on the sphere. Cover
$(\R/\Z)\times S^{2C-1}$ by finitely many sets $I_\alpha\times U_\alpha$,
$I_\alpha$ an interval, on which a fixed derivative
$\partial_t^{j_\alpha}\eta(R_tz)$ has absolute value at least $c/2$, and
take a subordinate smooth partition of unity $\rho_\alpha(t,z)$. By van
der Corput's lemma with amplitude \cite[Chapter~VIII, Section~1.2,
Corollary]{Stein1993}, for $j_\alpha\ge2$,
\[
 \Bigl|\int_{I_\alpha}\rho_\alpha(t,z)\,a(R_tz)\,e^{\ii T\eta(R_tz)}\,\dd t\Bigr|
 \le C_{j_\alpha}(cT)^{-1/j_\alpha}\int_{I_\alpha}\abs{\partial_t(\rho_\alpha a)}\,\dd t ,
\]
the amplitude vanishing at the endpoints. For $j_\alpha=1$, one
integration by parts using $\abs{\partial_t\eta}\ge c/2$ and the bound
on $\partial_t^2\eta$ gives $O(T^{-1})$. The constants are uniform in
$z$, and $j_\alpha\le2C$.
\end{proof}

\begin{prop}[Matrix primitives]\label{prop:matrix}
For all $C\ge1$ and $d\ge2$ there is a smooth
$P\colon S^{2C-1}\to\Mat_{d\times d}(\R)$ such that
\begin{equation}\label{eq:matrix-moments}
 Q=XP\ \text{is invertible everywhere},\qquad \av(P^\T Q)=0 .
\end{equation}
\end{prop}

\begin{proof}
Block-diagonal matrices inherit both properties from their blocks, and
every $d\ge2$ is a sum of $2$'s and at most one $3$. Let $f$ be as in
\cref{lem:curves}(a), $v=Xf=(s,t)$ and $u=J_2v=(-t,s)$.

\emph{$d=2$.} Put $P_2=f_1I+f_2J_2$, so $Q_2=sI+tJ_2\in\SO(2)$ and
$P_2^\T Q_2=\ip f{Xf}\,I+(f_1Xf_2-f_2Xf_1)\,J_2$. The first coefficient
is $\frac12X\abs f^2$ and the second has zero mean by
\cref{lem:curves}(a).

\emph{$d=3$.} Regard $f,v,u$ as vectors in the first two coordinates of
$\R^3$, let $\eta$ be as in \cref{lem:decay}, and for $T\ge1$ set
\[
 Q_0=\bigl[\,v,\ e_3\cos(T\eta)-u\sin(T\eta),\ -e_3\sin(T\eta)-u\cos(T\eta)\,\bigr].
\]
Its columns are orthonormal and $\det Q_0=\det[v,u,e_3]=1$, so
$Q_0\in\SO(3)$. Let $M_T=\av(Q_0)$. Its first column is $\av(Xf)=0$ and,
by \cref{lem:decay}, $\norm{M_T}_{C^0}\to0$ as $T\to\infty$. Put
$Q_1=Q_0-M_T$ and $P_1=I_XQ_1$, so $XP_1=Q_1$ and the first column of
$P_1$ is $p_1=f-\av(f)$.

Let $R=\diag(1,-1,1)$ and $D=\diag(1,1,-1)$. Under $z\mapsto-z$ we have
$v\mapsto Rv$, $u\mapsto-Ru$ and $\eta\mapsto-\eta$, hence
$Q_0(-z)=RQ_0(z)D$. Since $M_T$ is invariant, $M_T=RM_TD$, so
$Q_1(-z)=RQ_1(z)D$ and, by \cref{lem:primitive}, $P_1(-z)=RP_1(z)D$.
The matrix $\Omega=\av(P_1^\T Q_1)$ is skew, because
$\av X(P_1^\T P_1)=0$, and satisfies $\Omega=D\Omega D$. Therefore only
$\omega=\Omega_{12}=-\Omega_{21}$ can be nonzero. Since $p_1\perp e_3$
and $\av(p_1)=0$,
\[
 \omega=\av\ip{p_1}{e_3\cos(T\eta)-u\sin(T\eta)-M_Te_2}
 =-\av\bigl(\ip{p_1}u\sin(T\eta)\bigr),
\]
which tends to $0$ uniformly by \cref{lem:decay}. Let $P$ be $P_1$ with
its second column replaced by $p_2+\omega v$. As $\omega$ is invariant,
$XP=Q_1+\omega\,(Xv)e_2^\T$. Again $\av(P^\T XP)$ is skew and
$D$-symmetric, and its $(1,2)$ entry is
\[
 \omega+\omega\,\av\ip{p_1}{Xv}=\omega-\omega\,\av\ip{Xp_1}v
 =\omega-\omega\,\av\abs v^2=0 .
\]
Hence $\av(P^\T XP)=0$. Finally
$\norm{XP-Q_0}_{C^0}\le\norm{M_T}_{C^0}+\norm\omega_{C^0}\norm{Xv}_{C^0}<1$
for $T$ large, so $XP$ is invertible.
\end{proof}

\subsection{Formal corrections}

\begin{lem}[Borel lemma with parameters]\label{lem:borel}
Let $P$ be a compact manifold, possibly with boundary or corners, and let
$a_j\in C^\infty(P,\R^N)$, $j\ge0$. There is
$a\in C^\infty((-1,1)\times P,\R^N)$ whose Taylor series at $\epsilon=0$
is $\sum_j\epsilon^ja_j$. If $\Lambda$ is a continuous linear map
from $C^\infty(P,\R^N)$ to a Fr\'echet space (for instance, restriction of
some derivatives to a submanifold) with $\Lambda a_j=0$ for all $j$, then
$a$ can be chosen with $\Lambda a(\epsilon,\cdot)=0$ for every $\epsilon$.
\end{lem}

\begin{proof}
Fix $\chi\in C^\infty_c(-1,1)$ equal to $1$ near $0$. For $j\ge2$ choose
$\lambda_j\ge1$ so large that all derivatives of order at most $j-1$ of
$\chi(\lambda_j\epsilon)\epsilon^ja_j(x)$ are bounded by $2^{-j}$; this is
possible because each such derivative carries a factor $\epsilon^{i}$
with $i\ge1$ on the support $\abs\epsilon\le\lambda_j^{-1}$. Then
$a=a_0+\epsilon a_1+\sum_{j\ge2}\chi(\lambda_j\epsilon)\epsilon^ja_j$
converges in $C^\infty$ and has the required Taylor series. The cutoffs
do not depend on $x$, so $\Lambda$ passes through the sum.
\end{proof}

For a family of maps $P$ and a displacement $U$, in a flat frame of $D$,
\begin{equation}\label{eq:basic-identity}
 \gamma_D(P+U)_{\alpha\beta}=\gamma_D(P)_{\alpha\beta}
 +Y_\alpha\ip{Y_\beta P}U+Y_\beta\ip{Y_\alpha P}U
 -2\ip{Y_\alpha Y_\beta P}U+\gamma_D(U)_{\alpha\beta} .
\end{equation}
In particular, if $\ip{\dd_DP}U=0$, the linear part of the change of
partial metric is $-2\ip{\nabla^2_DP}U$.

\begin{lem}[Formal correction of partial metrics]\label{lem:formal}
Let $X$ be compact, $D$ an integrable distribution with a flat structure,
and $h_D$ a partial metric. Let $P_\epsilon$ be a smooth family with
\[
 \gamma_D(P_\epsilon)-h_D=\epsilon^{2L+1}S_\epsilon,\qquad L\ge1,
\]
and suppose the pairing map $T_{P_\epsilon}$ has, for $\epsilon\ne0$, a
right inverse $C_\epsilon$ such that $\widetilde C_\epsilon=\epsilon^LC_\epsilon$
extends smoothly through $\epsilon=0$. Then there is a smooth family
$\widehat U_\epsilon$ such that, with $U_\epsilon=\epsilon^{L+1}\widehat U_\epsilon$,
the error $\gamma_D(P_\epsilon+U_\epsilon)-h_D$ is flat at $\epsilon=0$.
\end{lem}

\begin{proof}
By continuity $T_{P_\epsilon}\widetilde C_\epsilon=\epsilon^L\Id$ for all
$\epsilon$. Write $U=\epsilon^Lv$ and consider
\begin{equation}\label{eq:formal-fixed}
 v=\widetilde C_\epsilon\bigl(0,\tfrac12(\epsilon S_\epsilon+\gamma_D(v))\bigr).
\end{equation}
Seek $v=\sum_{j\ge1}\epsilon^jv_j$. Since $\gamma_D(v)$ is quadratic and
$v=O(\epsilon)$, the coefficient of $\epsilon^j$ on the right depends only
on $v_1,\dots,v_{j-1}$, through finitely many derivatives and products.
Hence all $v_j$ are determined and smooth, and \cref{lem:borel} gives a
smooth $v=\epsilon\widehat v$ satisfying \eqref{eq:formal-fixed} up to a flat
error. Applying $T_{P_\epsilon}$, we obtain modulo flat terms
$\ip{\dd_DP}{U}=0$ and $2\ip{\nabla^2_DP}{U}=\epsilon^{2L+1}S+\gamma_D(U)$.
Inserting this in \eqref{eq:basic-identity} shows that
$\gamma_D(P+U)-h_D$ is flat.
\end{proof}

\subsection{Free families with flat metric error}
Let $X_a=\prod_{i=1}^aS^{2C_i-1}$ with Hopf generators $Y_1,\dots,Y_a$
and $D$ their span. The partial jet of $H\colon X_a\to\R^N$ has the
$a+s_a$ \emph{columns} $Y_iH$ and $Y_iY_jH$ ($i\le j$). Give the columns
$Y_iH$ and $Y_iY_iH$ weight $0$, and $Y_iY_jH$ with $i<j$ weight $j-1$.

\begin{thm}[Free families]\label{thm:free-families}
For $a\ge1$ and $C_1,\dots,C_a\ge1$ there are $\epsilon_a>0$ and smooth
families $H_\epsilon\colon X_a\to\R^{s_a+a+1}$, $\abs\epsilon<\epsilon_a$, such that:
\begin{enumerate}[label=(\roman*)]
\item $\gamma_D(H_\epsilon)-I_a$ is flat at $\epsilon=0$;
\item each column divided by $\epsilon^{\text{weight}}$ extends smoothly to
$\epsilon=0$, and these \emph{normalized columns} are linearly independent
for all $\abs\epsilon<\epsilon_a$.
\end{enumerate}
Consequently, for $\epsilon\ne0$, $H_\epsilon$ is $D$-free; the unit normal
$\nu_\epsilon$ to the normalized columns is smooth through $0$ and
perpendicular to the partial jet; and the minimum-norm right inverse
$C_{H,\epsilon}$ of the pairing map is such that $\epsilon^{a-1}C_{H,\epsilon}$
extends smoothly through $0$.
\end{thm}

\begin{proof}
The consequences follow from (ii): the number of columns is
$a+s_a=N-1$, and if $M_\epsilon$ is the matrix of normalized columns and
$\Delta_\epsilon$ the diagonal matrix of the powers $\epsilon^{\text{weight}}$, then
$T_{H_\epsilon}=\Delta_\epsilon M_\epsilon^\T$ and
$C_{H,\epsilon}=M_\epsilon(M_\epsilon^\T M_\epsilon)^{-1}\Delta_\epsilon^{-1}$; the
largest weight is $a-1$.

For $a=1$ take $H=c$ from \cref{lem:curves}(b), independent of $\epsilon$,
with $\nu=b$. Assume the statement for $a=m$ and put $L=m$. Let $c,b$ be
the curve and binormal of \cref{lem:curves}(b) on the new factor
$S^{2C_{m+1}-1}$, with generator $X=Y_{m+1}$. In
$\R^N=\R^{s_m+m+1}\times\R^3\times\R^{m-1}$, $N=s_{m+1}+m+2$, set
\[
 F_{0,\epsilon}=(H_\epsilon,c,0),\qquad
 T_\epsilon=\bigl[(\nu_\epsilon,0,0),(0,b,0),(0,0,e_1),\dots,(0,0,e_{m-1})\bigr],
\]
an orthonormal $N\times(m+1)$ frame. Choose $A=A_m\colon X_m\to\R^{m+1}$
from \cref{lem:partial-immersion}, $P$ and $Q=XP$ from
\cref{prop:matrix} with $d=m+1$, and define the displacement
\[
 Z_\epsilon=T_\epsilon\,P\,A .
\]
Each column of $T$ depends on one factor and the columns lie in
orthogonal blocks; hence
\begin{equation}\label{eq:frame-identities}
 T^\T T=I,\quad T^\T Y_iT=0,\quad T^\T XT=0,\quad (Y_iT)^\T XT=0,\quad Y_iXT=0 .
\end{equation}
The columns of $T$ are perpendicular to all first and second columns of
$F_0$, and the mixed columns $Y_iXF_0$ vanish. By \eqref{eq:basic-identity}
the linearization of $\gamma_D$ at $F_0$ kills $Z$, and
\eqref{eq:frame-identities} gives
\begin{equation}\label{eq:mixed}
 \ip{Y_iZ}{XZ}=\ip{PY_iA}{QA},\qquad T^\T Y_iXZ=QY_iA .
\end{equation}
The first expression has zero mean along $X$ by \eqref{eq:matrix-moments},
because $A$ does not depend on the new factor; the vectors $QY_iA$ are
linearly independent.

\emph{Second-order cancellation.} Put $e_{ij}=\ip{Y_iZ}{Y_jZ}$,
$e=\abs{XZ}^2$ and $w_i=-I_X\ip{Y_iZ}{XZ}$. For $\epsilon\ne0$ use
$C_{H,\epsilon}$ to choose $W_H$ with
\[
 \ip{Y_iH}{W_H}=w_i,\qquad 2\ip{Y_iY_jH}{W_H}=Y_iw_j+Y_jw_i+e_{ij},
\]
and set $W=\bigl(W_H,\ \tfrac{e}{2\abs{X^2c}^2}X^2c,\ 0\bigr)$. Since
$\ip{Xc}{X^2c}=0$, a direct computation with \eqref{eq:basic-identity}
shows that the linearization of $\gamma_D$ at $F_0$ maps $W$ to
$-\gamma_D(Z)$: the $(ij)$, $(iX)$ and $(XX)$ entries are $-e_{ij}$,
$Xw_i=-\ip{Y_iZ}{XZ}$ and $-e$. By the inductive hypothesis
$\widetilde W_\epsilon=\epsilon^{m-1}W_\epsilon$ is smooth through $0$. The family
\[
 P_\epsilon=F_{0,\epsilon}+\epsilon^LZ_\epsilon+\epsilon^{L+1}\widetilde W_\epsilon
\]
therefore satisfies
\[
 \gamma_D(P_\epsilon)-I_{m+1}=\diag\bigl(\gamma_D(H_\epsilon)-I_m,0\bigr)
 +\epsilon^{2L+1}S_3+\epsilon^{2L+2}S_4
\]
with $S_3,S_4$ smooth, and the first term is flat.

\emph{Independence.} Keep the old weights and give the new mixed columns
$Y_iXP_\epsilon$ weight $L$. At $\epsilon=0$ the normalized columns of
$P_\epsilon$ are the old normalized columns (in the first block), $Xc$
and $X^2c$ (in the second block), and $Y_iXZ_0$. The orthogonal
complement of the first two groups is spanned by the columns of $T_0$,
and by \eqref{eq:mixed} the projection of $Y_iXZ_0$ onto it is
$T_0QY_iA$. Hence all $N-1$ normalized columns are independent at
$\epsilon=0$, so on an interval, and as in the first paragraph the
pairing map of $P_\epsilon$ has a right inverse $C_\epsilon$ with
$\epsilon^LC_\epsilon$ smooth. \Cref{lem:formal} (the flat error is divisible
by $\epsilon^{2L+1}$) gives $U_\epsilon=O(\epsilon^{L+1})$ with flat metric error.
Since all weights are at most $L$, adding $U_\epsilon$ changes the normalized
columns by $O(\epsilon)$. Thus $H_{m+1,\epsilon}=P_\epsilon+U_\epsilon$ satisfies
(i) and (ii) on a smaller interval.
\end{proof}

\subsection{Normal collars and wrapping}

\begin{prop}[Wrapping]\label{prop:wrapping}
Let $X$ be compact, $D$ an integrable distribution of rank $m\ge1$ with
a flat structure and a flat partial metric $h_D$. Let
$H_\epsilon\colon X\to\R^q$ and $\nu_\epsilon$ be smooth through $\epsilon=0$, with
$\gamma_D(H_\epsilon)-h_D$ flat at $0$, and assume that for $\epsilon\ne0$ the map
$H_\epsilon$ is $D$-free, $\nu_\epsilon$ is a unit vector perpendicular to its
partial jet, and $\epsilon^KC_{H,\epsilon}$ extends smoothly through $0$ for
some integer $K\ge0$. On $\widehat X=X\times S^{2C-1}$ let
$\widehat D=D\oplus\R X_{\rm new}$ and $\widehat h=h_D+(X_{\rm new}^*)^2$.
Then for all large integers $k$ there are maps
$S_k\colon\widehat X\to\R^{q+1}$ such that, for all $j$ and $R$,
\begin{align}
 \norm{S_k}_{C^j}&\le C_jk^{\max(j-1,0)},\label{eq:wrap-jets}\\
 \norm{\gamma_{\widehat D}(S_k)-\widehat h}_{C^j}&\le C_{j,R}\,k^{-R},\label{eq:wrap-error}
\end{align}
and the partial normal second form of $S_k$ along $\widehat D$, restricted
to $\Sym^2D$, has smallest singular value at least
$c\,k^{-K/(2K+1)}\ge ck^{-1/2}$.
\end{prop}

\begin{proof}
Let $M=2K+1$, let $(a,b)=f$ be the planar curve of
\cref{lem:curves}(a) on $S^{2C-1}$, and fix $\bar a$ with $\abs a\le\bar a$. Work
in flat orthonormal frames $Y_\alpha$ of $D$.

\emph{Step 1: a normal collar.} On $X\times[-\bar a,\bar a]$ we seek
\[
 G_\epsilon(x,s)=H_\epsilon(x)+\epsilon^Ms\,\nu_\epsilon(x)+\epsilon^{2M-K}W(\epsilon,x,s),
 \qquad W|_{s=0}=\partial_sW|_{s=0}=0 .
\]
In the variable $t=\epsilon^Ms$ we have $G_t=\nu_\epsilon+\epsilon^{M-K}W_s$ and
$G_{tt}=\epsilon^{-K}W_{ss}$. Let $T_Gv=(\ip v{G_t},\ip v{\dd_DG},\ip v{\nabla^2_DG})$
and $R_H(r,y)=r\nu_\epsilon+C_{H,\epsilon}y$. Since $C_{H,\epsilon}$ takes values in
the span of the partial jet, $R_H$ is a right inverse of $T_G$ at
$(G,G_t)=(H_\epsilon,\nu_\epsilon)$. The differences of the entries of $T_G$ from
these values are $O(\epsilon^{M-K})$ and $O(\epsilon^M)$, while
$R_H=O(\epsilon^{-K})$; hence $A_G=T_GR_H=I+\epsilon^{M-2K}\Theta=I+\epsilon\Theta$,
with $\Theta$ smooth in $\epsilon$, $x$, $s$ and the $2$-jet of $W$. Consider
\begin{equation}\label{eq:collar}
 W_{ss}=\epsilon^KR_HA_G^{-1}\bigl(0,0,\ip{\dd_DG_t}{\dd_DG_t}\bigr).
\end{equation}
Every occurrence of $W$ on the right carries a positive power of $\epsilon$,
so the coefficient of $\epsilon^j$ determines $\partial_s^2W_j$ from
$W_0,\dots,W_{j-1}$; integrating twice with zero initial data gives
smooth coefficients, and \cref{lem:borel} realizes them by a smooth $W$
with both initial conditions. Then \eqref{eq:collar} holds up to a flat
error, so the physical residual
$R=G_{tt}-R_HA_G^{-1}(0,0,\ip{\dd_DG_t}{\dd_DG_t})$ is flat.

Let $E_{tt}=\abs{G_t}^2-1$, $E_{\alpha t}=\ip{Y_\alpha G}{G_t}$,
$E_{\alpha\beta}=\ip{Y_\alpha G}{Y_\beta G}-h_{\alpha\beta}$ and
$\theta_\alpha=\ip R{Y_\alpha G}$. The three components of
$T_GG_{tt}=(0,0,\ip{\dd_DG_t}{\dd_DG_t})+T_GR$ give
\[
 \partial_tE_{tt}=2\ip{G_t}R,\qquad
 \partial_tE_{\alpha t}=\tfrac12Y_\alpha E_{tt}+\theta_\alpha,\qquad
 \partial_t^2E_{\alpha\beta}=Y_\alpha\theta_\beta+Y_\beta\theta_\alpha
 -2\ip R{Y_\alpha Y_\beta G}.
\]
At $s=0$ we have $E_{tt}=E_{\alpha t}=0$,
$\partial_tE_{\alpha\beta}=-2\ip{\nu_\epsilon}{Y_\alpha Y_\beta H_\epsilon}=0$, and $E_{\alpha\beta}$
is flat. Since $\partial_s=\epsilon^M\partial_t$ and $s$ ranges over a fixed
interval, integration shows that all three errors are flat, with all
derivatives in $x$ and $s$.

\emph{Step 2: power maps.} Let $P_k(z)=(z_\ell^k)_\ell\big/\bigl(\sum_\ell\abs{z_\ell}^{2k}\bigr)^{1/2}$.
Then $P_k(R_tz)=R_{kt}P_k(z)$, so $X(\phi\circ P_k)=k(X\phi)\circ P_k$.
Moreover $\norm{P_k}_{C^j}\le C_jk^j$: at a point where
$m_z=\max_\ell\abs{z_\ell}\ge C^{-1/2}$, the numerator has norm at least
$m_z^k$ and its derivatives of order $j$ are at most $C_jk^jm_z^{k-j}$.

\emph{Step 3: wrapping.} Let $\epsilon=k^{-1/M}$, so $\epsilon^M=k^{-1}$, and
\[
 S_k(x,z)=\bigl(G_\epsilon(x,a(P_kz)),\ k^{-1}b(P_kz)\bigr).
\]
Every derivative of $G_\epsilon$ in $s$ carries the factor $\epsilon^M=k^{-1}$,
while $j$ derivatives of $a\circ P_k$ or $b\circ P_k$ cost $k^j$; this
gives \eqref{eq:wrap-jets}. With $\varrho=(Xa)\circ P_k$ and
$\varsigma=(Xb)\circ P_k$ we have $\varrho^2+\varsigma^2=1$,
$Y_\alpha S_k=(Y_\alpha G,0)$ and $X_{\rm new}S_k=(\varrho G_t,\varsigma)$, so the entries of
$\gamma_{\widehat D}(S_k)-\widehat h$ are $E_{\alpha\beta}$, $\varrho E_{\alpha t}$ and
$\varrho^2E_{tt}$ evaluated at $s=a(P_kz)$. Flatness in $\epsilon$ absorbs
every power of $k$ produced by the chain rule, proving
\eqref{eq:wrap-error}.

\emph{Margin.} Compare the first columns $(Y_\alpha G,0)$, $(\varrho G_t,\varsigma)$
and the second columns $(Y_\alpha Y_\beta G,0)$ with
$(Y_\alpha H_\epsilon,0)$, $(\varrho\nu_\epsilon,\varsigma)$ and $(Y_\alpha Y_\beta H_\epsilon,0)$; the
differences are $O(\epsilon^{M-K})$ and $O(\epsilon^M)$. The comparison second
columns are perpendicular to $(\varrho\nu_\epsilon,\varsigma)$, so their projection off
the comparison first columns is $(\Pi^D_{H_\epsilon}\nabla^2_DH_\epsilon,0)$. For
unit $\Xi\in\Sym^2D$,
$\abs{\Pi^D_H\nabla^2_DH(\Xi)}=\min_v\abs{J_D(H)(-v,\Xi)}\ge\sigma_{\min}(J_D(H))
=\norm{C_{H,\epsilon}}^{-1}\ge c\epsilon^K$. The comparison Gram matrices are
uniformly positive and all second jets are bounded, so the projector
formula changes the normal second form by $O(\epsilon^{M-K})=O(\epsilon^{K+1})$.
Hence the margin is at least $\tfrac c2\epsilon^K=\tfrac c2k^{-K/(2K+1)}$.
\end{proof}

\begin{cor}[Model maps]\label{cor:model}
Let $n\ge2$, $C_1,\dots,C_n\ge1$, and let $Y_1,\dots,Y_n$ be the Hopf
generators of $X_n=\prod_{i=1}^nS^{2C_i-1}$. For all large $k$ there are
maps $S_k\colon X_n\to\R^{s_n+1}$ satisfying \eqref{eq:wrap-jets},
\eqref{eq:wrap-error} with $\widehat h=I_n$, whose partial normal second form
has smallest singular value at least $ck^{-1/2}$ on
$\Sym^2\spanop(Y_1,\dots,Y_{n-1})$.
\end{cor}

\begin{proof}
\Cref{thm:free-families} with $a=n-1$ gives families into
$\R^{s_{n-1}+n}=\R^{s_n}$ with $K=n-2$; apply \cref{prop:wrapping}.
\end{proof}
\section{Exact metric correction}\label{sec:correction}

This section proves \cref{prop:repair}: an immersion with polynomially
controlled jets and phase margin, whose metric error is polynomially
small of sufficiently high order, can be corrected to an exact
isometric immersion. The basic step (\cref{lem:increment}) adds a
prescribed positive tensor to the metric by explicit oscillations along
admissible normals; an iteration with smoothing (\cref{lem:iteration})
produces exact solutions. Throughout, norms refer to a uniform atlas as
in \cref{setup:uniform}, and $C$ denotes constants depending only on the
indicated data.

\subsection{Smoothing}

\begin{lem}[Smoothing operators]\label{lem:smoothing}
For every integer $r\ge1$ there are linear operators $S_\ell$,
$0<\ell\le\ell_0$, acting on maps and on tensors through their chart
components, such that for all $m$:
\begin{enumerate}[label=(\roman*)]
\item $\abs{S_\ell u}_{m,\ell}\le C_{m,r}\norm u_{C^0}$ and
$\abs{S_\ell G}^{(2)}_{m,\ell}\le C_{m,r}\norm G_{C^2}$;
\item if $\tau\le\ell\le t\le1$ and $\abs u_{r,t}\le\Lambda_0$, then
$\abs{u-S_\ell u}_{m,\tau}\le C_{m,r}\bigl[\Lambda_0(\ell/t)^r+(\tau/t)^r\abs u_{m,t}\bigr]$,
and the same holds for $\abs{\cdot}^{(2)}$ in place of $\abs\cdot$.
\end{enumerate}
\end{lem}

\begin{proof}
Let $\kappa$ be an even bump supported in the unit ball and
$\kappa_\lambda(x)=\lambda^{-n}\kappa(x/\lambda)$. Choose $r+1$ distinct
$\lambda_a\in[\frac12,1]$ and solve the Vandermonde system
$\sum_ac_a=1$, $\sum_ac_a\lambda_a^p=0$ ($1\le p\le r$); then
$\rho=\sum_ac_a\kappa_{\lambda_a}$ has $\int\rho=1$ and vanishing moments
of orders $1,\dots,r$. Let $\{\zeta_i\}$ be a partition of unity
subordinate to the charts, with $\operatorname{supp}\zeta_i\subset B_2$
and uniform bounds, and put
$S_\ell u=\sum_i\zeta_i\,(\rho_\ell*u_i)$, where $u_i$ is the chart
representative and $\rho_\ell(x)=\ell^{-n}\rho(x/\ell)$. Differentiating
the kernel gives (i). For (ii), the vanishing moments and Taylor's
formula give $\norm{u-S_\ell u}_{C^j}\le C\ell^{r-j}\norm u_{C^r}\le
C\Lambda_0\ell^{r-j}t^{-r}$ for $j\le r$, while for $j>r$ we use
$\norm{u-S_\ell u}_{C^j}\le C\norm u_{C^j}$ and $\tau^j\le(\tau/t)^rt^j$.
Only suprema and the bounded overlap of the charts enter.
\end{proof}

\subsection{Oscillatory modes}
For an immersion $F$ let $L_F(V)=\ip{\dd F}{\dd V}+\ip{\dd V}{\dd F}$ be the
linearized metric, so that
\begin{equation}\label{eq:quadratic-identity}
 \gamma(F+V)=\gamma(F)+L_F(V)+\gamma(V).
\end{equation}
For a covector field $\xi=\dd\psi$ that is good for $F$, let
$\beta_\psi\colon\nu_F\to\Sym^2(\ker\dd\psi)^*$, $v\mapsto\ip{B_F}v|_{\ker\dd\psi}$;
it is onto, its kernel is $E_{\dd\psi}$, and we write
$J_\psi=\beta_\psi^*(\beta_\psi\beta_\psi^*)^{-1}$.

\begin{lem}[Oscillatory modes]\label{lem:modes}
Let $F$ be an immersion of $B_3$ with $cI\le\gamma(F)$, let $\psi$ be a
function with $\abs{\dd\psi}\ge c$ such that $\dd\psi$ is good for $F$ with
margin at least $c$, and let $0<\tau\le\ell\le1$. Assume
$\abs F^{(2)}_{m,\ell}+\abs\psi_{m+2,\ell}\le K_m$ for all $m$. For each
integer $p\ge1$ there is a linear differential operator $\mathcal Z_{p,\tau}$,
whose coefficients are polynomials in $\tau$ with coefficients depending
smoothly on finitely many derivatives of $F$ and $\psi$ (and on a fixed
partition of unity), such that for a complex symmetric tensor $h$ and a complex
section $v_f$ of $E_{\dd\psi}$, both supported in a set $S\subset B_2$, the
field $Z=\mathcal Z_{p,\tau}(h,v_f)$ is supported in $S$ and
\[
 L_F\bigl(Ze^{\ii\psi/\tau}\bigr)=(h+\mathfrak e)\,e^{\ii\psi/\tau},
\]
where, with $\abs{(h,v_f)}_{m}=\abs h_{m,\ell}+\abs{v_f}_{m,\ell}$,
\begin{gather*}
 \abs Z_{m,\ell}\le C_m\abs{(h,v_f)}_{m+p},\qquad
 \abs{\mathfrak e}_{m,\ell}\le C_m\Bigl(\frac\tau\ell\Bigr)^p\abs{(h,v_f)}_{m+p},\\
 \bigl|Z-v_f+\tfrac12J_\psi(h|_{\ker\dd\psi})\bigr|_{m,\ell}\le C_m\frac\tau\ell\,\abs{(h,v_f)}_{m+p}.
\end{gather*}
The constants depend on $m$, $p$, $c$ and finitely many $K_j$.
\end{lem}

\begin{proof}
By linearity and a fixed partition of unity we may assume that $S$ lies
in a ball of fixed radius carrying coordinates with $x^1=\psi$; their
bounds depend only on $c$ and the $K_j$. Write $g=\gamma(F)$,
$Z=\dd F(g^{-1}u)+v$ with $u_i=\ip{\partial_iF}Z$ and $v$ normal. Then
\[
 L_F(Z)_{ij}=\partial_iu_j+\partial_ju_i-2\Gamma^k_{ij}u_k-2\ip{B_{ij}}v,
\]
and conjugation by $e^{\ii\psi/\tau}$ adds
$(\ii/\tau)(\delta_{i1}u_j+\delta_{j1}u_i)$. Indices $a,b$ run from $2$ to
$n$. Put $T(u)_{ab}=\frac12(\partial_au_b+\partial_bu_a)-\Gamma^k_{ab}u_k$
and $v=v_f+J_\psi\bigl(T(u)-\frac12h_H\bigr)$, $h_H=(h_{ab})$; then the
$(ab)$ equations hold exactly. The remaining equations become
$(\ii/\tau+\cL)u=k$, where
\begin{equation}\label{eq:mode-system}
\begin{aligned}
 (\cL u)_1&=\partial_1u_1-\Gamma^k_{11}u_k-\ip{B_{11}}{J_\psi T(u)},&
 k_1&=\tfrac12h_{11}+\ip{B_{11}}{v_f}-\tfrac12\ip{B_{11}}{J_\psi h_H},\\
 (\cL u)_a&=\partial_1u_a+\partial_au_1-2\Gamma^k_{1a}u_k-2\ip{B_{1a}}{J_\psi T(u)},&
 k_a&=h_{1a}+2\ip{B_{1a}}{v_f}-\ip{B_{1a}}{J_\psi h_H}.
\end{aligned}
\end{equation}
A residual $e$ in this system produces the metric residual $2e_1$ in the
$(11)$ entry, $e_a$ in the $(1a)$ entries, and $0$ in the $(ab)$ entries.
Set
\[
 u=\frac\tau\ii\sum_{l=0}^{p-1}\Bigl(-\frac\tau\ii\cL\Bigr)^lk ,
\]
whose residual is $(-1)^{p-1}(\tau/\ii)^p\cL^pk$. Each application of the
first-order operator $\cL$ costs one derivative, i.e.\ a factor
$\ell^{-1}$ in the slow norms; this gives all three estimates.
\end{proof}

\subsection{Phase data}
The increments need phases that are good, together with all the phases
created by quadratic interactions.

\begin{defn}[Phase data]\label{defn:phase-data}
Let $F_0$ be an immersion and $h_0$ a positive tensor. \emph{Phase data}
for $(F_0,h_0)$ with constant $c_*>0$ consist of:
\begin{enumerate}[label=(\alph*)]
\item functions $\chi_i$, $i\in I$, with $\sum_i\chi_i^2=1$ and uniform
bounds, each supported in a ball $B_2$ of some chart, and a colouring
of $I$ by at most $\Lambda'$ colours such that equally coloured supports
are disjoint;
\item for each $i$, functions $\phi_{i,1},\dots,\phi_{i,s_n}$ with uniform
bounds whose differentials are constant in the chart of $\chi_i$ and
form a \emph{rank-one basis}: every symmetric matrix is uniquely
$A=\sum_r\varpi_{i,r}(A)\,\dd\phi_{i,r}^2$, with linear functionals
$\varpi_{i,r}$ satisfying $\varpi_{i,r}(h_0)\ge c_*$ on
$\operatorname{supp}\chi_i$;
\item for every \emph{label} $\lambda=(i,r)$, and every pair of distinct
labels $\lambda,\lambda'$ whose supports meet, the covectors
$\dd\phi_\lambda$, $2\dd\phi_\lambda$ and $\dd\phi_\lambda\pm\dd\phi_{\lambda'}$
have length at least $c_*$ and are good for $F_0$ with margin at least
$c_*$ on the corresponding supports;
\item for each label a constant \emph{seed} vector $a_\lambda\in\R^N$ whose
orthogonal projection onto $E_{\dd\phi_\lambda}(F_0)$ has length at least
$c_*$ on $\operatorname{supp}\chi_i$.
\end{enumerate}
\end{defn}

By \cref{lem:projector}, conditions (c) and (d) persist, with $c_*/2$,
for all immersions $F$ with $\norm{F-F_0}_{C^2}\le\rho_0$, where
$\rho_0>0$ depends on $c_*$ and $\norm{F_0}_{C^2}$; for such $F$ we use the
unit normals $n_\lambda(F)$ obtained by projecting $a_\lambda$ onto
$E_{\dd\phi_\lambda}(F)$ and normalizing. Likewise (b) persists, with
$c_*/2$, for tensors $A$ with $\norm{A-h_0}_{C^0}\le\eta_0$.

\begin{lem}[Finite positive increments]\label{lem:increment}
Fix phase data for $(F_0,h_0)$ and $\rho_0,\eta_0$ as above, and an
integer $q\ge1$. Let $F$ and $H$ satisfy $\norm{F-F_0}_{C^2}\le\rho_0$,
$\norm{H-h_0}_{C^0}\le\eta_0/2$ and, for some $0<\ell\le1$,
$\abs F^{(2)}_{m,\ell}+\abs H_{m,\ell}\le K_m$ for all $m$. If
$0<\delta\le\tau\le\ell$ and $\tau/\ell\le\theta$, where $\theta>0$ depends
on $q$, the phase data and finitely many $K_j$, then an explicit finite
differential construction gives $U$ with, for every $m$,
\begin{equation}\label{eq:increment}
 \abs U_{m,\tau}\le C_m\,\delta\tau,\qquad
 \bigl|\gamma(F+U)-\gamma(F)-\delta^2H\bigr|_{m,\tau}
 \le C_m\Bigl[\delta\Bigl(\frac\tau\ell\Bigr)^q+\frac{\delta^3}\tau\Bigr].
\end{equation}
The constants depend on $m$, $q$, the phase data and finitely many $K_j$.
Each summand of $U$ is supported in the support of one $\chi_i$, and $U$
depends smoothly on additional parameters on which $F$ and $H$ depend
smoothly, with the same estimates in full norms.
\end{lem}

\begin{proof}
Put $p=q+2$ and $b_\lambda(A)=\chi_i\varpi_{i,r}(A)^{1/2}$ for $\lambda=(i,r)$,
so that $A=\sum_\lambda b_\lambda(A)^2\dd\phi_\lambda^2$ whenever
$\norm{A-h_0}_{C^0}\le\eta_0$.

\emph{Primary oscillations.} For such $A$, let
$Z_\lambda=\mathcal Z_{p,\tau}\bigl(0,\sqrt2\,\delta\tau\,b_\lambda(A)n_\lambda(F)\bigr)$ be given by
\cref{lem:modes} with phase $\phi_\lambda$, and
$U_1(A)=\operatorname{Re}\sum_\lambda Z_\lambda e^{\ii\phi_\lambda/\tau}$. Then
$\abs{U_1}_{m,\tau}\le C\delta\tau$ and
$\abs{L_F(U_1)}_{m,\tau}\le C\delta\tau(\tau/\ell)^p$. The product
$\gamma(U_1)=\dd U_1\cdot\dd U_1$ is a finite sum of terms with phases
$0$, $\pm2\phi_\lambda$ and $\pm\phi_\lambda\pm\phi_{\lambda'}$ for interacting labels.
The phase-zero terms pair each label with its conjugate; their sum is
\[
 \delta^2\bigl(A+\mathcal T(A)\bigr),\qquad \abs{\mathcal T(A)}_{m,\ell}\le C\tfrac\tau\ell ,
\]
since the leading part of $Z_\lambda$ is $\sqrt2\delta\tau b_\lambda n_\lambda$, $\abs{n_\lambda}=1$,
and every other contribution involves a slow derivative or a correction
from \cref{lem:modes}. The map $\mathcal T$ is smooth, and for some
fixed loss $l_0$,
$\abs{\mathcal T(A)-\mathcal T(\bar A)}_{m,\ell}\le C(\tau/\ell)\abs{A-\bar A}_{m+l_0,\ell}$.
Let $A_0=H$ and $A_{l+1}=H-\mathcal T(A_l)$ for $l<q$. For $\tau/\ell$ small
all $A_l$ stay within $\eta_0$ of $h_0$, and by induction
$\abs{A_{l+1}-A_l}_{m,\ell}\le C(\tau/\ell)^{l+1}$. With $A=A_q$,
\[
 \bigl|A+\mathcal T(A)-H\bigr|_{m,\ell}=\abs{\mathcal T(A_q)-\mathcal T(A_{q-1})}_{m,\ell}\le C(\tau/\ell)^{q+1}.
\]

\emph{Secondary oscillations.} Write the nonzero-phase part of
$\gamma(U_1)$ as $\operatorname{Re}\sum_\Psi Q_\Psi e^{\ii\Psi/\tau}$, where $\Psi$ runs
over the doubled and interacting phases and $\abs{Q_\Psi}_{m,\ell}\le
C\delta^2$. By phase data (c), \cref{lem:modes} applies to each $\Psi$; let
$U_2=\operatorname{Re}\sum_\Psi\mathcal Z_{p,\tau}(-Q_\Psi,0)e^{\ii\Psi/\tau}$. Then
$\abs{U_2}_{m,\tau}\le C\delta^2\le C\delta\tau$ and $L_F(U_2)$ cancels the
nonzero-phase part of $\gamma(U_1)$ up to $C\delta^2(\tau/\ell)^p$.

\emph{Conclusion.} Let $U=U_1+U_2$. By \eqref{eq:quadratic-identity},
$\gamma(F+U)-\gamma(F)-\delta^2H$ consists of the linear residuals, the
mean error $\delta^2(A+\mathcal T(A)-H)$, and
$2\operatorname{sym}(\dd U_1\cdot\dd U_2)+\gamma(U_2)$. Since
$\abs{\dd V}_{m,\tau}\le\tau^{-1}\abs V_{m+1,\tau}$ and the weighted norms are
submultiplicative, the last terms are $O(\delta^3/\tau+\delta^4/\tau^2)=O(\delta^3/\tau)$,
and \eqref{eq:increment} follows. All operations are derivatives,
products, matrix inverses and square roots of functions bounded below,
applied in locally finite sums of bounded multiplicity.
\end{proof}

\subsection{The iteration}
Fix phase data for $(F_0,h_0)$ with $\rho_0,\eta_0$ as in
\cref{lem:increment}, and put
\[
 \mathcal W_m(t;G,H)=\abs G^{(2)}_{m,t}+\abs H_{m,t},\qquad r_k=13(k+1),
\]
and fix $\Lambda_1\ge4\bigl(\norm{F_0}_{C^2}+\rho_0+\norm{h_0}_{C^0}\bigr)$.

\begin{lem}[Iteration with smoothing]\label{lem:iteration}
Let $k_0\ge8$ and $0<\rho_1\le\rho_0/4$. There is $t_*>0$, depending on
$k_0$, $\rho_1$, $\Lambda_1$, the phase data and finitely many norms of $h_0$, with
the following property. Suppose $0<t_0\le t_*$ and $G_0,H_0$ are smooth
with
\[
 \gamma(G_0)+t_0^{2k_0}H_0=h,\quad \norm{G_0-F_0}_{C^2}\le\rho_0/2,\quad
 \norm{H_0-h_0}_{C^0}\le\eta_0/4,\quad \mathcal W_{r_{k_0}}(t_0;G_0,H_0)\le\Lambda_1 .
\]
Then a sequence of increments $U_j$ given by \cref{lem:increment}
converges in every $C^m$ to a smooth $G_\infty$ with $\gamma(G_\infty)=h$ and
$\norm{G_\infty-G_0}_{C^2}\le\rho_1$. More precisely, the $j$-th step has a
scale $t_j$, with $t_{j+1}=t_j^{5/4}$, and a stage $k_j\ge k_0$, nondecreasing
and tending to infinity, and
\begin{equation}\label{eq:increment-sizes}
 \norm{U_j}_{C^m}\le C_m(k_j)\,t_j^{\,k_j+\frac54(1-m)}\qquad(m\ge0),
\end{equation}
where $C_m(k)$ depends only on $m$, $k$ and the data above. Each
transition from one stage to the next may be postponed by any finite
number of steps without changing the constants $C_m(k)$; hence any
prescribed conditions of the form $t_j\le\vartheta_k$ at the entrance of
stage $k$ can be imposed. The same holds for countable uniform atlases
and, with full norms and one common schedule, for families depending on
a compact parameter; then \eqref{eq:increment-sizes} holds in full source
and parameter norms.
\end{lem}

\begin{proof}
\emph{One step.} Suppose at scale $t$ and \emph{stage} $k\ge k_0$ we have
$\gamma(G)+\delta^2H=h$ with $\delta=t^k$, $\norm{G-F_0}_{C^2}\le3\rho_0/4$,
$\norm{H-h_0}_{C^0}\le\eta_0/4$ and $\mathcal W_{r_k}(t;G,H)\le\Lambda_1$. Set
\begin{equation}\label{eq:scales}
 \ell=t^{9/8},\qquad \tau=t^{5/4},\qquad q=r=r_k,\qquad
 \delta'\in\{\tau^k,\tau^{k+1}\},
\end{equation}
let $S_\ell$ be the smoothing of \cref{lem:smoothing} of order $r$, and
apply \cref{lem:increment} to
\[
 \bar G=S_\ell G,\qquad \bar H=S_\ell\bigl(H-(\delta'/\delta)^2h_0\bigr).
\]
By \cref{lem:smoothing}(i) all slow norms of $\bar G,\bar H$ at scale $\ell$
are bounded in terms of $\Lambda_1$, so the constants of \cref{lem:increment} at
stage $k$ are fixed; by (ii) and $(\delta'/\delta)^2\le t^{k/2}$, the data
stay in the neighbourhoods required there when $t$ is small. Put
$G'=G+U$ and $H'=(\delta')^{-2}(h-\gamma(G'))$. By
\eqref{eq:quadratic-identity}, with $E=\gamma(\bar G+U)-\gamma(\bar G)-\delta^2\bar H$
and $\Cross(V,U)_{ij}=\ip{\partial_iV}{\partial_jU}+\ip{\partial_jV}{\partial_iU}$,
\begin{equation}\label{eq:true-defect}
 (\delta')^2\bigl(H'-S_\ell h_0\bigr)=\delta^2\bigl(H-S_\ell H\bigr)-E-\Cross(G-\bar G,U).
\end{equation}
No replacement of $G$ by its smoothing occurs in this identity.

\emph{Estimates.} We have $(\tau/\ell)^q=(\ell/t)^r=t^{13(k+1)/8}$ and
$\delta'\ge\tau^{k+1}$. Using \eqref{eq:increment}, \cref{lem:smoothing}(ii)
and $\abs{\dd U}_{m,\tau}\le C\delta$, the terms on the right of
\eqref{eq:true-defect}, divided by $(\delta')^2$, are bounded in
$\abs\cdot_{m,\tau}$ by $C_m(k)\bigl(1+\mathcal W_m(t;G,H)\bigr)$ times
\[
 \frac{\delta(\tau/\ell)^q}{\tau^{2(k+1)}}=t^{\frac{k-7}8},\qquad
 \frac{\delta^3/\tau}{\tau^{2(k+1)}}=t^{\frac{2k-15}4},\qquad
 \frac{\delta(\ell/t)^r+\delta(\tau/t)^r}{\tau^{2(k+1)}}\le t^{\frac{k-7}8}.
\]
For $k\ge8$ all exponents are at least $1/8$, so
\begin{equation}\label{eq:defect-bound}
 \abs{H'-S_\ell h_0}_{m,\tau}\le C_m(k)\,t^{1/8}\bigl(1+\mathcal W_m(t;G,H)\bigr).
\end{equation}
Moreover $\abs{G}^{(2)}_{m,\tau}\le\norm G_{C^2}+(\tau/t)\abs G^{(2)}_{m,t}$,
$\abs U^{(2)}_{m,\tau}\le C\delta/\tau$, $\norm{S_\ell h_0-h_0}_{C^0}\le C\ell$ and
$\abs{S_\ell h_0}_{m,\tau}\le\norm{h_0}_{C^0}+C t^{1/8}$. Hence
\begin{equation}\label{eq:recurrence}
 \mathcal W_m(\tau;G',H')\le\tfrac{\Lambda_1}4+C_m(k)\,t^{1/8}\bigl(1+\mathcal W_m(t;G,H)\bigr).
\end{equation}
At the controlled order $m=r_k$, a finite smallness condition on $t$
preserves $\mathcal W_{r_k}\le\Lambda_1$ and the neighbourhood conditions, for either
choice of $\delta'$. From $\abs U_{m,\tau}\le C\delta\tau$ we get
$\norm U_{C^m}\le C_m(k)\,t^{k+\frac54(1-m)}$.

\emph{The schedule.} Start with $(t_0,k_0,G_0,H_0)$, take
$\delta'=\tau^k$ and replace $t$ by $\tau=t^{5/4}$ after each step; the
scales $t_j$ decrease super-exponentially. While $k$ is fixed, for each
$m$ the quantities $x_j=\mathcal W_m(t_j;G_j,H_j)$ are finite and satisfy
$x_{j+1}\le\Lambda_1/4+c_j(1+x_j)$ with $c_j\to0$, so $\limsup_jx_j\le\Lambda_1/4$. Hence
after finitely many steps $\mathcal W_{r_{k+1}}\le\Lambda_1/2$ and the stage-$(k+1)$
smallness conditions hold; we then take $\delta'=\tau^{k+1}$ once, which
moves to stage $k+1$ with $\mathcal W_{r_{k+1}}\le\Lambda_1$. We also require at stage $k$
that $\norm{U_j}_{C^{\lfloor k/2\rfloor}}\le\rho_1t_j/8$; this is a finite
condition on $t_j$ because $k+\frac54\bigl(1-\lfloor k/2\rfloor\bigr)>1$. Every
stage ends, so $k\to\infty$; for each $m$, all but finitely many
increments satisfy $\norm{U_j}_{C^m}\le\rho_1t_j/8$, and
$\sum_jt_j<1$ when $t_*$ is small. Thus $G_j$ converges in every $C^m$, the
total $C^2$ displacement is at most $\rho_1$, and
$\gamma(G_\infty)=\lim(h-\delta_j^2H_j)=h$ since the $H_j$ are bounded.

For compact parameters we smooth in source and parameter variables and
use full norms; only source derivatives enter the metric, and all
thresholds are suprema over the parameter space. For countable atlases
only suprema and bounded overlap were used.
\end{proof}

\begin{rem}[The choice of scales]\label{rem:scales}
The reserve $(\delta')^2S_\ell h_0$ kept in the defect is what keeps the
normalized defect $H'$ close to the positive tensor $h_0$, so that every
step adds a \emph{positive} tensor. The exponents in \eqref{eq:scales} make
both small ratios equal, $\tau/\ell=\ell/t=t^{1/8}$, so that the accuracy
$q=r=13(k+1)$ of the increments and of the smoothing gains
$t^{13(k+1)/8}$, which beats the normalization loss
$\delta/\tau^{2(k+1)}=t^{-(3k+5)/2}$ with the margin $t^{(k-7)/8}$; the
quadratic error $\delta^3/\tau$ is harmless once $k\ge8$. Increasing the stage
$k$ is needed for convergence in high norms, since
$\norm{U}_{C^m}\lesssim t^{k+\frac54(1-m)}$.
\end{rem}

\subsection{Polynomial entrance estimates}

\begin{prop}[Polynomial metric repair]\label{prop:repair}
Fix $n\ge2$, $N\ge s_n+1$, the data of a uniform atlas on an $n$-manifold,
ellipticity constants $0<c<C$, and $A,\kappa\ge0$, $b>0$. There is an integer
$K_{\rm rep}=K_{\rm rep}(A,\kappa,b)$ with the following property. Let $0<\epsilon<1$
and let $F_\epsilon$ be immersions into $\R^N$ and $h_\epsilon$ positive tensors with
\[
 cI\le\gamma(F_\epsilon)\le CI,\qquad \norm{F_\epsilon}_{C^{119}}\le C_{\rm ref}\,\epsilon^{-A},\qquad
 \mu(F_\epsilon,x)\ge c_{\rm ph}\,\epsilon^\kappa\ \ \forall x,
\]
\[
 \norm{h_\epsilon-\gamma(F_\epsilon)}_{C^{117}}\le C_{\rm err}\,\epsilon^{K_{\rm rep}} .
\]
Then for all sufficiently small $\epsilon$ there is a smooth $F^*_\epsilon$ with
\[
 \gamma(F^*_\epsilon)=h_\epsilon,\qquad \norm{F^*_\epsilon-F_\epsilon}_{C^2}\le\epsilon^b,\qquad
 \mu(F^*_\epsilon,x)\ge\tfrac12c_{\rm ph}\,\epsilon^\kappa .
\]
$K_{\rm rep}$ depends only on $A,\kappa,b$ and the atlas data; the
prefactors affect only how small $\epsilon$ must be, and higher norms of
$F_\epsilon,h_\epsilon$ affect only the length of the iteration. The statement
holds for countable uniform atlases and, with full norms, for families
depending on a compact parameter. No regularity in $\epsilon$ is claimed.
\end{prop}

We say that a quantity is \emph{polynomial} if it is bounded by
$C\epsilon^{-p}$, or below by $c\,\epsilon^{p}$, where $p$ depends only on
$A,\kappa$ and the atlas data.

\begin{proof}
\emph{Good root directions.} For a second form $B$ at a point let
$D_B(\xi)$ be the sum of squares of the $q_n\times q_n$ minors of
$B\circ\Sym^2(\abs\xi^2I-\xi\xi^\T)$. It is a nonnegative homogeneous
polynomial of degree $8q_n$, positive exactly at good covectors, and by
Cauchy--Binet $D_B(\xi)$ is the product of the squared singular values
of $B|_{\Sym^2\ker\xi}$ for unit $\xi$. Hence the phase margin gives
$\norm{D_B}\ge c\,\epsilon^{2q_n\kappa}$ for the coefficient norm. On the zero-sum
hyperplane of $\R^{n+1}$, the $s_n$ squares of $(e_i-e_j)/\sqrt{n+1}$,
$i<j$, sum to the identity and are linearly independent: a relation
$\sum c_{ij}(x_i-x_j)^2=0$ on the hyperplane gives a graph Laplacian
vanishing on the hyperplane and on $(1,\dots,1)$, hence all $c_{ij}=0$.
Transport these covectors to $T^*_x$ by a $\gamma(F_\epsilon)$-isometry and a
rotation $O$. For every nonzero nonnegative polynomial the set of
rotations for which some transported root is a zero is a proper analytic
subset; so $\max_O\min_{\rm roots}D/\norm D$ is a positive lower
semicontinuous function on the compact set of normalized polynomials and
uniformly elliptic metrics, hence bounded below. The selected root
covectors $\xi_r$ have $D_B(\xi_r)\ge c\,\epsilon^{2q_n\kappa}$, and since
$\norm{B}\le C\epsilon^{-A}$, $\sigma_{\min}(B|_{\Sym^2\ker\xi_r})\ge
c\,\epsilon^{q_n\kappa+(q_n-1)A}$. The metric $\gamma(F_\epsilon)$ has positive coefficients
$1$ in this basis.

\emph{Refinement and colours.} The $C^3$ bound controls the variation of
$\gamma(F_\epsilon)$ and $B_{F_\epsilon}$. Cover the manifold by balls of radius
$\epsilon^{g_0}$ in the given charts, with $g_0$ fixed and large, freeze the root
covectors at the centres, and use them as constant differentials on each
ball; this preserves the goodness margins and the positivity of the
coefficients up to factors $\frac12$. The overlap of the refined cover is
bounded, cutoff derivatives are polynomial, and the refined supports are
coloured by a bounded number of colours. Normalize the cutoffs so that
$\sum_i\chi_i^2=1$.

\emph{Weights.} Order the finitely many pairs (colour, root) and multiply
the phase with index $l$ by $\epsilon^{-Wl}$, dividing its coefficient by
$\epsilon^{-2Wl}$. For $W$ fixed and large, every interacting sum or
difference, divided by its dominant weight, is polynomially close to a
good primary covector, hence good with polynomial margin; doubled
phases are good trivially. Since $N\ge s_n+1$, the admissible line or
space $E_{\xi}$ is nonzero, and at each centre some coordinate vector
projects onto it with length at least $N^{-1/2}$; a further polynomial
refinement keeps half of this. This gives phase data for
$(F_\epsilon,\gamma(F_\epsilon))$ with polynomial constant $c_*$, and all constants in
\cref{lem:increment,lem:iteration} at stage $k_0=8$ are polynomial.

\emph{Entrance.} By \cref{lem:projector}, a protected $C^2$ radius
$\rho_0=c\epsilon^R$ with $R>A+\kappa+1$ (enlarged for the finitely many
geometric conditions above) preserves half the phase margin. Let
$\rho_1=\epsilon^{R+b+2}$ and $\Lambda_1=C\epsilon^{-(2A+1)}$. Every smallness condition
on $t$ at stage $8$ has the form $C_i\epsilon^{-a_i}t^{f_i}\le c_i\epsilon^{d_i}$
with $f_i>0$; choose $\varsigma$ with $\varsigma f_i>a_i+d_i+1$ for all $i$,
$\varsigma>2A+2$ and $16\varsigma-A>R+b+3$. Put $t_0=\epsilon^\varsigma$, $h_0=\gamma(F_\epsilon)$ and
\[
 \delta_0=t_0^8,\qquad G_0=\sqrt{1-\delta_0^2}\,F_\epsilon,\qquad
 H_0=h_0+\delta_0^{-2}\bigl(h_\epsilon-h_0\bigr),
\]
so that $\gamma(G_0)+\delta_0^2H_0=h_\epsilon$. For $1\le j\le117$,
$t_0^j\norm{F_\epsilon}_{C^{j+2}}\le C\epsilon^{\varsigma j-A}$ and
$t_0^j\norm{h_0}_{C^j}\le C\epsilon^{\varsigma j-2A}$. If $P_0$ bounds the remaining
polynomial losses, choose $K_{\rm rep}>16\varsigma+P_0+2$; then
$\abs{H_0-h_0}_{117,t_0}=O(\epsilon^{K_{\rm rep}-16\varsigma-P_0})$, so
$\mathcal W_{117}(t_0;G_0,H_0)\le\Lambda_1$ and $H_0$ lies in the required neighbourhood.
The rescaling costs $\norm{G_0-F_\epsilon}_{C^2}=O(\epsilon^{16\varsigma-A})=o(\rho_1)$.
\Cref{lem:iteration} gives the exact solution within the remaining
budget, and \cref{lem:projector} gives the phase margin. Only suprema,
bounded overlap and a fixed number of labels entered, so nothing depends
on the number of charts; for compact parameters we refine product charts
and freeze source covectors only.
\end{proof}
\section{Isometric immersions into small balls}\label{sec:immersion}

\subsection{Composition with local phases}
Let $(M,g)$ be a closed Riemannian $n$-manifold and
$L\colon TM\to M\times\R^p$ an isometric bundle monomorphism with
component one-forms $\alpha_1,\dots,\alpha_p$, so that
$g=\sum_\ell\alpha_\ell^2$. For an integer $C\ge1$ consider
$M\times(S^{2C-1})^p$ with the coefficient distribution $D=D_{L(TM)}$ of
\cref{defn:coefficient} and its coefficient metric $h_{L(TM)}$. For a
subbundle $E\subset TM$ we write $D_{L(E)}\subset D$ for the
corresponding subdistribution.

\begin{prop}[Local phases]\label{prop:local-phases}
Let $n\ge2$, $N\ge s_n+1$, and let $E\subset TM$ be a hyperplane
subbundle. Assume that for every $C\ge1$ and all large $k$ there are maps
$S_k\colon M\times(S^{2C-1})^p\to\R^N$ such that, for all $j,R$,
\begin{enumerate}[label=(\alph*)]
\item $\norm{S_k}_{C^j}\le C_jk^{\max(j-1,0)}$ for derivatives in all
variables;
\item $\norm{\gamma_D(S_k)-h_{L(TM)}}_{C^j}\le C_{j,R}k^{-R}$;
\item the partial normal second form of $S_k$ along $D$ has smallest
singular value at least $ck^{-1/2}$ on $\Sym^2D_{L(E)}$.
\end{enumerate}
Then for every $r>0$ there is a smooth isometric immersion
$F\colon(M,g)\to B_r(0)\subset\R^N$ for which every nonzero covector
annihilating $E$ is good. In particular $F$ is phase regular.
\end{prop}

\begin{proof}
\emph{Nets and colours.} For $K\ge1$ choose a maximal
$K^{-1}$-separated set $\{p_i\}$ in $(M,g)$. For $K$ large, volume
comparison in normal coordinates bounds the number of balls
$B(p_i,4K^{-1})$ meeting a given one, uniformly in $K$. Take bumps
supported in $B(p_i,2K^{-1})$, positive on $B(p_i,K^{-1})$, and normalize
them by the square root of their sum of squares to get
$\sum_i\chi_i^2=1$ with $\abs{\partial^j\chi_i}\le C_jK^j$. Colour the
supports with a fixed number $C$ of colours so that equally coloured
supports are disjoint. We fix this $C$, and with it the maps $S_k$,
before choosing $k$, $K$ and $T$.

\emph{Phase maps.} In normal coordinates at $p_i$ let $\varphi_{\ell i}$ be the
linear function with $\dd\varphi_{\ell i}(p_i)=\alpha_\ell(p_i)$. For $T\ge K$
define $z_\ell\colon M\to\C^C$ by
\begin{equation}\label{eq:phase-maps}
 (z_\ell)_c(x)=\sum_{\mathrm{colour}(i)=c}\chi_i(x)\,e^{2\pi\ii T\varphi_{\ell i}(x)},
 \qquad H(x)=S_k\bigl(x,z_1(x),\dots,z_p(x)\bigr).
\end{equation}
Each summand extends by zero, and disjointness within a colour gives
$\abs{z_\ell}^2=\sum_i\chi_i^2=1$; thus $z_\ell$ is a smooth map into
$S^{2C-1}$. The phases are local functions; the forms $\alpha_\ell$ need
not be closed.

\emph{Rescaled charts.} Use normal charts of radius $3T^{-1}$, with
coordinates $y\in B_3$ equal to $T$ times normal coordinates. They form
a uniform atlas, uniformly in $T$, and $T^2g$ is uniformly elliptic in $y$.
Put $e_{K,T}=K^{-1}+K/T$ and $C_{\ell a}=T\alpha_\ell(\partial_{y_a})$. In these
charts every derivative of $z_\ell$ is bounded: derivatives of cutoffs
cost $K/T\le1$, and the phase rates $T\dd\varphi_{\ell i}(\partial_{y_a})$ are
bounded. Base derivatives of $S_k$ cost $T^{-1}$. By the chain rule and (a),
\begin{equation}\label{eq:initial-jets}
 \norm H_{C^j}\le C_jk^{\max(j-1,0)} .
\end{equation}

\emph{First columns and metric error.} With $X_\ell$ the Hopf generators,
the comparison first columns are $\Xi_a=\sum_\ell C_{\ell a}X_\ell S_k$, evaluated
at the same arguments. Replacing $\dd\varphi_{\ell i}$ by $\alpha_\ell$ costs
$O(K^{-1})$ on $\operatorname{supp}\chi_i$, differentiating cutoffs costs $K/T$,
and base derivatives cost $T^{-1}$; hence $\partial_{y_a}H-\Xi_a=O(e_{K,T})$,
and $j$ further derivatives cost at most $C_jk^j$. Since
$(C_{\ell a})_\ell=L(T\partial_{y_a})$ and $L$ is isometric, the Gram matrix of
the $\Xi_a$ is $T^2g$ up to the partial metric error of $S_k$. Hence, for all
$j,R$,
\begin{equation}\label{eq:initial-error}
 \norm{\gamma(H)-T^2g}_{C^j}\le C_jk^je_{K,T}+C_{j,R}k^{-R}.
\end{equation}

\emph{Second form.} The comparison second columns
$\sum_{\ell,r}C_{\ell a}C_{rb}X_\ell X_rS_k$ differ from $\partial_{y_a}\partial_{y_b}H$ by
$O(ke_{K,T})$: derivatives of the coefficients and base derivatives cost
$T^{-1}$, and differentiating a first-column error uses at most the
$O(k)$ second derivatives of $S_k$. For $v,w\in T_xM$ the comparison
second form is $T^2\nabla^2_DS_k(Lv,Lw)$, and its projection off
$\spanop(\Xi_a)=\dd S_k(D)$ is the partial normal second form pulled back by
the isometry $TL\colon(TM,T^2g)\to L(TM)$. By (c) it has margin
$\ge ck^{-1/2}$ on $\Sym^2E$. The first-jet projectors differ by
$O(e_{K,T})$ and the second jet is $O(k)$, so the second form of $H$ has
margin at least $\frac c2k^{-1/2}$ on $\Sym^2E$ provided
$k^{3/2}e_{K,T}\to0$.

\emph{Correction.} Apply \cref{prop:repair} in the rescaled atlas with
$\epsilon=k^{-1}$, $A=118$, $\kappa=1/2$ and $b=2$, and let $K_0=K_{\rm rep}$.
Choose
\[
 a>K_0+119,\qquad K=k^a,\qquad T=k^{2a}.
\]
Then $e_{K,T}=2k^{-a}$, so \eqref{eq:initial-error} at order $117$ is
$o(k^{-K_0})$ (taking $R>K_0$), and $k^{3/2}e_{K,T}\to0$. All exponents are
chosen before $k$, and the constants of the fixed families $S_k$ only
affect how large $k$ must be. For large $k$ we obtain $H_*$ with
\[
 \gamma(H_*)=T^2g,\qquad \norm{H_*-H}_{C^2}\le k^{-2}
\]
in the rescaled atlas. By \cref{lem:projector} this changes the second
form by $O(k^{-1})=o(k^{-1/2})$, so the covectors annihilating $E$ remain
good. Finally $F=H_*/T$ satisfies $\gamma(F)=g$ and
$\sup\abs F\le(\norm{S_k}_{C^0}+1)/T\to0$.
\end{proof}

\subsection{Parallelizable sources}

\begin{cor}\label{cor:parallelizable-immersion}
Every smooth metric on a closed parallelizable $n$-manifold, $n\ge2$, is
induced by a phase-regular immersion into an arbitrarily small ball of
$\R^{s_n+1}$.
\end{cor}

\begin{proof}
Orthonormalize a global frame and let $L=(\alpha_1,\dots,\alpha_n)$ be the dual
coframe, an isometric isomorphism $TM\to M\times\R^n$. Then $D_{L(TM)}$ is
spanned by all Hopf generators of $(S^{2C-1})^n$, and the maps of
\cref{cor:model} (independent of $x$) satisfy (a)--(c) of
\cref{prop:local-phases} with $E=\ker\alpha_n$.
\end{proof}
\section{Exact-metric perturbations and embeddings}\label{sec:embedding}

In this section $M$ is closed. We show that a phase-regular isometric
immersion can be perturbed, keeping the metric, into an embedding
(\cref{thm:embedding}). The perturbations are produced by the iteration
of \cref{sec:correction}; their first variations are computed in
\cref{prop:probes}, and the linear algebra of \cref{sec:algebra} shows
that they span enough directions to separate points.

\subsection{Probes}

\begin{defn}[Normal oscillations]\label{defn:oscillation}
Let $F_0$ be a phase-regular immersion. A \emph{normal oscillation} is a
section $A=\chi\,\nu\otimes\dd\psi^2$ of $\Sym^2T^*M\otimes\nu_{F_0}$, where
$\chi$ is a cutoff supported in a chart, $\dd\psi$ is nonzero and good
near $\operatorname{supp}\chi$, and $\nu$ is a normal field with $\nu\in E_{\dd\psi}$
there; $\nu$ may vanish.
\end{defn}

\begin{prop}[Probes]\label{prop:probes}
Let $F_0\colon M\to\R^N$ be a smooth phase-regular immersion of a closed
$n$-manifold, $n\ge2$, $N\ge s_n+1$, and $h_0=\gamma(F_0)$. Fix normal
oscillations $A_l=\chi_l\nu_l\otimes\dd\psi_l^2$, $1\le l\le L$ (repetitions
allowed), and integers $r\ge2$, $k\ge\max(8,2r)$. There are weights
$w_l>0$, distinct for distinct list entries, a radius $\rho_p>0$, and
for every sufficiently small $t>0$ a jointly smooth family $F_{t,u}$,
$u=(u_{l,1},u_{l,2})_l$, $\abs u<\rho_p$, with $\gamma(F_{t,u})=h_0$, such that
the following holds. Put
\[
 \tau=t^{5/4},\qquad \sigma=t^{k-5/4},\qquad a=t^{k+5/4},\qquad
 c_l=\cos(w_l\psi_l/\tau),\quad s_l=\sin(w_l\psi_l/\tau).
\]
After a smooth orthogonal identification of $\nu_{F_{t,u}}$ with
$\nu_{F_0}$, the identified second form $\widetilde B$ satisfies
\begin{equation}\label{eq:probes}
\begin{aligned}
 \partial_{u_{l,1}}\widetilde B&=\sigma A_lc_l+R_{B,l1}, &
 \partial_{u_{l,1}}F_{t,u}&=-aw_l^{-2}\chi_l\nu_lc_l+R_{V,l1},\\
 \partial_{u_{l,2}}\widetilde B&=\sigma A_ls_l+R_{B,l2}, &
 \partial_{u_{l,2}}F_{t,u}&=-aw_l^{-2}\chi_l\nu_ls_l+R_{V,l2},
\end{aligned}
\end{equation}
and, uniformly for $\abs u<\rho_p$, with functions $\eta_B,\eta_V\to0$ as
$t\to0$,
\begin{equation}\label{eq:probe-errors}
\begin{gathered}
 \norm{F_{t,u}-F_0}_{C^r}\le C\,t^{k+\frac54(1-r)},\qquad
 \norm{\partial_uF_{t,u}}_{C^1}\le Ct^k,\qquad
 \norm{F_{t,u}}_{C^3}\le C,\\
 \abs{R_{B,li}}\le\sigma\bigl(\eta_B(t)+C\abs u\bigr),\qquad
 \abs{R_{V,li}}\le a\bigl(\eta_V(t)+C\abs u\bigr).
\end{gathered}
\end{equation}
\end{prop}

\begin{proof}
\emph{Phase data.} Construct phase data for $(F_0,h_0)$ as in the proof
of \cref{prop:repair} (at one fixed $\epsilon$), and add one label for each
list entry, with phase $w_l\psi_l$ and support $\operatorname{supp}\chi_l$. The
weights $w_l$ are inserted into the weight hierarchy, so that all
doubled and interacting phases, including those between probe and
background labels, are good. All choices are made before $t$. Extend the
parameter ball to a torus by a smooth map that equals the coordinates on
a smaller ball and takes values in a small ball, so that
\cref{lem:iteration} applies with a compact parameter space.

\emph{First step.} Let $\delta=t^k$, $\ell=t^{9/8}$, $\delta_1=\tau^k$, and
$G_0=\sqrt{1-\delta^2}F_0$, which has the same normal spaces as $F_0$. Run
the construction of \cref{lem:increment} with $q=13(k+1)$, where the
probe labels receive the prescribed free amplitudes
\begin{equation}\label{eq:probe-amplitude}
 v_{f,l}=-\delta\tau\,\chi_l\,w_l^{-2}\nu_l\,(u_{l,1}-\ii u_{l,2}),
\end{equation}
and the background labels receive $\sqrt2\delta\tau b_\lambda(A)n_\lambda$ as before.
The real part of the leading probe mode is the value term in
\eqref{eq:probes}. Its mean contribution to the metric is
$\delta^2H_{\rm probe}(u)$, $H_{\rm probe}=\sum_l\chi_l^2\abs{\nu_l}^2\abs{u_l}^2\dd\psi_l^2/(2w_l^2)$
to leading order. The background tensor is $A=A_q$, obtained from
$A_0=\bigl(1-(\delta_1/\delta)^2\bigr)h_0-H_{\rm probe}(u)$ by the $q$ substitutions
\[
 A_{j+1}=\bigl(1-(\delta_1/\delta)^2\bigr)h_0-H_{\rm probe}(u)-\mathcal T(A_j,u),
\]
where $\mathcal T$ now includes the corrections of the probe modes. A
small parameter ball keeps the $A_j$ in the positive neighbourhood.
Distinct labels have no phase-zero cross terms, so all phase-zero terms
are sesquilinear in the amplitude of a single label; hence the probe
contributions, and inductively the $A_j$, are even in $u$. Their second
$u$-derivatives are bounded independently of $t$, because only source
variables are differentiated and the square roots have uniform reserves;
so $\partial_uA_j=O(\abs u)$. Then correct the nonzero-phase quadratic terms
as in \cref{lem:increment}, and let $U_0$ be the resulting increment,
$G_1=G_0+U_0$ and $H_1=\delta_1^{-2}(h_0-\gamma(G_1))$. The normalized errors
are $O\bigl(t^{(k+13)/8}+t^{(2k-5)/4}\bigr)$, so $G_1,H_1$ satisfy the entrance
conditions of \cref{lem:iteration} at scale $t_1=\tau$ and stage $k$, with
the weighted bound $\mathcal W_{r_k}(t_1;G_1,H_1)\le\Lambda_1$.

\emph{First variations.} Two derivatives of \eqref{eq:probe-amplitude}
times $e^{\ii w_l\psi_l/\tau}$ give $\sigma A_l$ times $c_l$ or $s_l$. Slow
derivatives and the corrections of \cref{lem:modes} contribute
$O(\sigma\tau/\ell)$ to the second-derivative columns and $O(a\tau/\ell)$ to the
values; the $u$-dependence of the background contributes $O(\sigma\abs u)$
and $O(a\abs u)$; the secondary increment contributes $O(\sigma^2)$ in $C^2$
and $O(\delta^2)=O(a\sigma)$ in $C^0$.

\emph{Tail.} Let $C_*\ge C_m(k)$ for $m\in\{1,2,3,r\}$, where $C_m(k)$ are
the constants of \eqref{eq:increment-sizes} in full norms. At the entrance
of every later stage $k'>k$ we impose $C_m(k')\,t_j^{k'-k}\le C_*$ at these
orders, as \cref{lem:iteration} permits. Then every later increment
satisfies $\norm{U_j}_{C^m}\le C_*\,t_j^{\,k+\frac54(1-m)}$ for these $m$, and
since $t_{j+1}=t_j^{5/4}$ the sums are dominated by their first terms.
Summing from $t_1=t^{5/4}$, the tail satisfies
\begin{align*}
 \norm{\mathrm{Tail}}_{C^2_xC^1_u}&\le2C_*t^{\frac{5k}4-\frac{25}8}=o(\sigma),\\
 \norm{\mathrm{Tail}}_{C^1_xC^1_u}&\le2C_*t^{\frac{5k}4-\frac{25}{16}}=o(t^k),\\
 \norm{\partial_u\mathrm{Tail}}_{C^0}&\le2C_*t^{\frac{5k}4}=o(a),
\end{align*}
with gaps $(2k-15)/8$, $(4k-25)/16$ and $(k-5)/4$, positive for $k\ge8$.
At order $r$ the same sum is $o(t^{k+\frac54(1-r)})$ because $k\ge2r$, and
at order $3$ the first increment is $O(t^{k-5/2})$. This gives the first
line of \eqref{eq:probe-errors}.

\emph{Second forms.} Since $\gamma(F_{t,u})=h_0$, \eqref{eq:gauss} gives
$B=\partial^2F-\Gamma(h_0)\partial F$; the $u$-derivative of the connection term is
$O(t^k)=o(\sigma)$. If $\Pi_{t,u}$ is the normal projection of $F_{t,u}$ and
$\iota$ the inclusion of $\nu_{F_0}$, then
$\Pi_{t,u}\iota(\iota^*\Pi_{t,u}\iota)^{-1/2}$ is an orthogonal isomorphism
$\nu_{F_0}\to\nu_{F_{t,u}}$ whose distance to $\iota$ and whose $u$-derivative
are $O(t^k)$. The resulting errors are $o(\sigma)$, which completes the
proof of \eqref{eq:probes} and \eqref{eq:probe-errors}.
\end{proof}

\subsection{Admissible normal directions}\label{sec:algebra}

\begin{lem}[Spaces of quadratic forms]\label{lem:quadratic-span}
Let $V$ be a Euclidean space, $\cP\subset\Sym^2V$ a linear subspace, and
$d=\max_\xi\dim\cP\xi$, where $\cP\xi=\{Q\xi:Q\in\cP\}$. Then
$\dim\cP\le d(d+1)/2$, and if $d\ge2$ equality holds only if $\cP=\Sym^2U$
for a $d$-dimensional subspace $U$.
\end{lem}

\begin{proof}
The case $d=0$ is trivial. Choose $\xi_0$ with $\dim\cP\xi_0=d$ and
$\xi_0\not\perp\cP\xi_0$; such points form a nonempty Zariski-open set,
since a nonzero quadratic form cannot vanish on a nonempty open set. Put
$U_0=\cP\xi_0$ and $E=U_0\cap\xi_0^\perp$, so $\dim E=d-1$. Choose
$Q_1,\dots,Q_d\in\cP$ with $Q_i\xi_0$ independent and let $A(\xi)$ have
columns $Q_i\xi$. Near $\xi_0$ every $Q\in\cP$ satisfies $Q\xi=A(\xi)c_Q(\xi)$
with $c_Q=(A^*A)^{-1}A^*Q\xi$ smooth. If $Q\xi_0=0$, then $c_Q(\xi_0)=0$,
and differentiating gives $Qv=A(\xi_0)\,\dd c_Q(\xi_0)v\in U_0$ for all $v$.
Thus $\im Q\subset U_0\cap\xi_0^\perp=E$, i.e.\ $Q\in\Sym^2E$. Hence
$\dim\cP\le d+\dim\Sym^2E=d(d+1)/2$.

Suppose equality and $d\ge2$. Then $\Sym^2E\subset\cP$ is the kernel of
evaluation at $\xi_0$. Let $\pi$ be the projection onto $E^\perp$ and
$\cL=\pi\cP\subset\Hom(V,E^\perp)$; then $\dim\cL=d$. If $\xi$ has nonzero
component in $E$, then $(\Sym^2E)\xi=E$, so $\dim\cL\xi\le1$; the
corresponding $2\times2$ minors are polynomials in $\xi$, so
$\dim\cL\xi\le1$ for all $\xi$. If some $A\in\cL$ had rank at least two,
pick $x,y$ with $Ax,Ay$ independent. For $A'\in\cL$, pointwise dependence at
$x,y,x+y$ gives $A'x=cAx$ and $A'y=cAy$ with one scalar $c$. If $Az\ne0$,
then $Az$ is independent of $Ax$ or of $Ay$, and comparing at $x+z$ or
$y+z$ gives $A'z=cAz$; if $Az=0$, both comparisons give
$A'z\in\R Ax\cap\R Ay=0$. So $A'=cA$, contradicting
$\dim\cL\ge2$. Hence every nonzero member of $\cL$ has rank one, and two
members with different image lines would give independent values at a
vector outside both kernels, contradicting $\dim\cL\xi\le1$. So all images
lie in one line $\R f$. Every
$Q\in\cP$ then has image in $U=E\oplus\R f$, so $Q\in\Sym^2U$, and
$\cP=\Sym^2U$ by dimension.
\end{proof}

\begin{prop}[Admissible value directions]\label{prop:admissible-span}
Let $\dim V=n$, let $B\colon\Sym^2V\to W$ be phase regular (some
$\xi\in V^*$ has $B$ injective on $\Sym^2\ker\xi$), $K=\ker B$, $d=\dim K$, and
$E_\xi=B(\Sym^2\ker\xi)^\perp$ for good $\xi$. Let
\[
 \cR(K)=\{P\in\Sym^2V:\ P\xi\in K\xi\text{ for every good }\xi\}.
\]
Then $\dim\cR(K)\le d(d+1)/2$, $(\spanop_\xi E_\xi)^\perp=B(\cR(K))$, and
\begin{equation}\label{eq:value-dimension}
 \dim\spanop_\xi E_\xi=\dim W-\dim\cR(K)+d\ \ge\ \dim W-\frac{d(d-1)}2 .
\end{equation}
If moreover $n\ge3$, $B$ is onto and $\dim W=q_n+1$, then
$\dim\spanop_\xi E_\xi\ge n+1$ unless
\begin{equation}\label{eq:exceptional}
 K\subset\Sym^2U\quad\text{for a hyperplane }U\subset V,
\end{equation}
in which case $U$ is unique, $\cR(K)=\Sym^2U$, and the span has dimension $n$.
\end{prop}

\begin{proof}
Goodness of $\xi$ means that $Q\mapsto Q\xi$ is injective on $K$. For a
basis $Q_1,\dots,Q_d$ of $K$, the condition $P\in\cR(K)$ is the polynomial
identity $Q_1\xi\wedge\dots\wedge Q_d\xi\wedge P\xi=0$ on the open cone of good
covectors, so $\cR(K)$ is a linear space whose evaluation rank equals $d$
on that cone and is at most $d$ everywhere. \Cref{lem:quadratic-span}
gives the dimension bound. A vector orthogonal to all $E_\xi$ lies in
every $B(\Sym^2\ker\xi)\subset\im B$; write it as $B(P)$. For good $\xi$ it
equals $B(P_\xi)$ with $P_\xi\xi=0$, so $(P-P_\xi)\in K$ and $P\xi\in K\xi$;
conversely $P\in\cR(K)$ gives $B(P)\in B(\Sym^2\ker\xi)$ for each good $\xi$.
This proves the second identity, and \eqref{eq:value-dimension} follows
from $K\subset\cR(K)$.

In the onto case $d=s_n-q_n-1=n-1\ge2$ and the lower bound in
\eqref{eq:value-dimension} is $n$. Equality means $\dim\cR(K)=d(d+1)/2$, i.e.\
$\cR(K)=\Sym^2U$ for a hyperplane $U$ by \cref{lem:quadratic-span}, and then
$K\subset\Sym^2U$. Conversely, if $K\subset\Sym^2U$ then $K\xi=U$ for good $\xi$, so
$\Sym^2U\subset\cR(K)$ and equality holds; $U=K\xi$ is unique.
\end{proof}

\begin{prop}[The exceptional locus]\label{prop:exceptional}
Let $n\ge3$, $\dim W=q_n+1$, and let $\mathcal O\subset\Hom(\Sym^2V,W)$ be
the open set of onto, phase-regular maps. The set $\mathcal E\subset\mathcal O$
defined by \eqref{eq:exceptional} is a smooth, relatively closed
submanifold. At every $B\in\mathcal E$ there are a good $\xi$ and $\nu\in E_\xi$
such that the variation $\dot B=\nu\otimes\xi^2$, i.e.\ $P\mapsto P(\xi,\xi)\nu$,
is not tangent to $\mathcal E$.
\end{prop}

\begin{proof}
For $B\in\mathcal E$ write $K=\ker B\subset\Sym^2U$, $U=e^\perp$, $\abs e=1$. For good
$\xi$ the map $Q\mapsto Q\xi=Q(\xi-\ip\xi ee)$ is injective on $K$ with image
$U$; in particular no nonzero $\zeta\in U$ satisfies $K\zeta=0$, for otherwise
$K\xi$ would lie in a subspace of dimension $n-2$.

\emph{Submanifold.} The map $B\mapsto\ker B$ is a submersion from onto maps
to $\Gr_{n-1}(\Sym^2V)$, so it suffices to treat the set of kernels.
These are parametrized by pairs $(U,K)$ with $K\in\Gr_{n-1}(\Sym^2U)$, a
Grassmann bundle over the space of hyperplanes. An infinitesimal
rotation $u\mapsto\ip u\zeta e$ ($\zeta\in U$) of $U$ moves $Q\in K$ by
$2e\sym(Q\zeta)$, which lies in the complement $e\sym U$ of $\Sym^2U$; it
vanishes for all $Q\in K$ only if $\zeta=0$. Variations within $\Sym^2U$
are the usual Grassmannian tangent vectors. Hence the parametrization
is an immersion. It is injective, since $U=K\xi$ for any good $\xi$, and
$U$ depends continuously on $K$; so it is an embedding. Limits of
exceptional kernels in $\mathcal O$ are exceptional by compactness of the
space of hyperplanes.

\emph{Transversality.} Let $A=B|_{K^\perp}$ and $G=(A^*A)^{-1}$. For a
variation $\dot B$, the kernel, written as a graph over $K$ in $K^\perp$, has
derivative $\dot K=-A^{-1}\dot B|_K$. If the variation is tangent to $\mathcal E$,
differentiating $Q_s(e_s,e_s)=0$ for $Q_s\in K_s$ and using $Qe=0$ gives
$\dot K(Q)(e,e)=0$ for all $Q\in K$. Take a good covector, project it along
$e$ to get a good $z\in U$, and choose $Q_0\in K$ with $Q_0z=z$, so
$Q_0(z,z)=\abs z^2>0$. Each $\xi_t=z+te$ is good. Let
$\nu_t=(A^*)^{-1}(e\sym\xi_t)$; since $e\sym\xi_t\perp K$ we have
$B^*\nu_t=e\sym\xi_t$, which vanishes on $\Sym^2\ker\xi_t$, so $\nu_t\in E_{\xi_t}$.
For $\dot B=\nu_t\otimes\xi_t^2$ we get $\dot K(Q)=-Q(z,z)\,G(e\sym\xi_t)$ and
\[
 \dot K(Q_0)(e,e)=-\abs z^2\bigl(\ip{G(e\sym z)}{e\sym e}+t\ip{G(e\sym e)}{e\sym e}\bigr).
\]
The coefficient of $t$ is nonzero because $G$ is positive and
$e\sym e\in K^\perp$. For all but one value of $t$ the variation is not
tangent to $\mathcal E$.
\end{proof}

\begin{lem}[Parametric avoidance]\label{lem:avoidance}
Let $P\subset\R^p$ be open, $Y$ a second-countable manifold of dimension
$m$, and $\Phi\colon P\times Y\to\R^b$ smooth. If the derivative of $\Phi$ has
rank greater than $m$ at every point of a set $Z\subset\Phi^{-1}(0)$, then
the projection of $Z$ to $P$ has measure zero.
\end{lem}

\begin{proof}
Near each point of $Z$, $m+1$ suitable components of $\Phi$ cut out a
submanifold of dimension $p-1$ containing $Z$ locally; its projection to
$P$ is null by Sard's theorem. Countably many such neighbourhoods cover $Z$.
\end{proof}

\subsection{Separation of points}
For a compact $P\subset(M\times M)\setminus\Delta$, a map \emph{separates} $P$ if
it takes different values at the two points of every pair in $P$.

\begin{lem}[Separation on compact pair sets]\label{lem:separation}
Let $n\ge3$, $N=s_n+c$ with $c\ge1$, and let $F\colon M\to\R^N$ be a smooth
phase-regular immersion of a closed manifold. For every compact
$P\subset(M\times M)\setminus\Delta$, $r\ge2$ and $\epsilon>0$ there is a smooth
phase-regular immersion $G$ with $\gamma(G)=\gamma(F)$, $\norm{G-F}_{C^r}<\epsilon$,
which separates $P$.
\end{lem}

\begin{proof}
Replace $P$ by $P\cup P^\T$ and let $C_0$ be the union of its two
projections. Put $q=q_n$; the normal spaces have dimension $q+c$, and
phase regularity gives $\rank B\ge q$. Second forms are written in local
orthonormal frames of $TM$ and of $\nu_F$, transported to nearby maps by
the identification of \cref{prop:probes}.

\emph{Removal principle.} Let $G$ be a smooth phase-regular immersion with
$\gamma(G)=\gamma(F)$, and let $Q\subset P$ be compact. Let $\mathcal U$ be an open set of
second forms (invariant under the frame changes) containing $B_G(x)$ for
all first points $x$ of pairs in $Q$, and let $\Sigma\subset\mathcal U$ be a submanifold,
closed in $\mathcal U$, with local defining maps $\Phi_\Sigma$ (or $\Sigma=\mathcal U$, with no
equations). Suppose that
at every $(x,y)\in Q$ with $G(x)=G(y)$ and $B_G(x)\in\Sigma$ there are normal
oscillations $A_l=\chi_l\nu_l\otimes\dd\psi_l^2$, supported near $x$ and away from
$y$, such that the vectors
\begin{equation}\label{eq:limit-columns}
 \bigl(\dd\Phi_\Sigma(A_l(x)),0\bigr),\qquad \bigl(0,\chi_l\nu_l(x)\bigr),\qquad
 \bigl(0,\dd G(v)\bigr)\ \ (v\in T_xM)
\end{equation}
span a space of dimension greater than $2n$. Then arbitrarily
$C^r$-small exact-metric perturbations of $G$ have no such pairs in $Q$.
Indeed, since $\Sigma$ is closed in $\mathcal U$, the set of such pairs is compact,
and by compactness finitely many oscillations work on a neighbourhood
$\mathcal N$ of it. Apply \cref{prop:probes} to the
list in which every oscillation appears twice, with weights
$w_{l,1}\ne w_{l,2}$. At a point $(x,y)$, combine each cosine and sine
column with the coefficients $(c_l,s_l)$ of its own weight: the
normalized second-form and value columns become
$(A_l,-w_{l,j}^{-2}\chi_l\nu_l)$ up to $o(1)+O(\abs u)$, uniformly, and the
response at $y$ is controlled by the global error. Since
$\bigl(\begin{smallmatrix}1&1\\-w_{l,1}^{-2}&-w_{l,2}^{-2}\end{smallmatrix}\bigr)$
is invertible, bounded combinations isolate both kinds of columns.
Divide the $\Phi_\Sigma$-rows by $\sigma$, the value rows by $a$, and multiply the
derivatives in $x$ by $a$; their $\Phi_\Sigma$-entries become
$(a/\sigma)\partial_x\Phi_\Sigma(B)=O(\tau^2)$ by the $C^3$ bound, and their value entries
converge to $\dd G$. Hence for $\abs u$ and then $t$ small the derivative of
$(x,y,u)\mapsto\bigl(\Phi_\Sigma(B_{t,u}(x)),\,G_{t,u}(x)-G_{t,u}(y)\bigr)$ has rank greater
than $2n$ on $\mathcal N$, and $C^2$-convergence excludes such pairs outside $\mathcal N$.
\Cref{lem:avoidance} gives a parameter $u$ for which none remain. By
\eqref{eq:probe-errors} the perturbation is $C^r$-small, and it can be
chosen to preserve any previously established positive separation margin
on a compact set of pairs, and the phase regularity.

\emph{Rank $q$.} Let $\mathcal U$ be the open set of matrices of rank at
least $q$, which contains all phase-regular second forms, and $\Sigma_q\subset\mathcal U$
the closed submanifold of matrices of rank $q$, of codimension $nc$. At $B\in\Sigma_q$ with kernel $K$ ($\dim K=n$) and cokernel $L=(\im B)^\perp$
($\dim L=c$), the normal space of $\Sigma_q$ is $\Hom(K,L)$, via
$\dot B\mapsto\pi_L\dot B|_K$. Every good $\xi$ has $E_\xi=L$, and the variations
$\nu\otimes\xi^2$ project to $Q\mapsto Q(\xi,\xi)\nu$; as $\xi$ ranges over the open cone
of good covectors and $\nu$ over $L$, these span $\Hom(K,L)$, since a quadratic
form vanishing on an open cone is zero. The span in \eqref{eq:limit-columns}
has dimension $nc+c+n>2n$. The set of pairs with $\rank B(x)=q$ is compact,
because lower rank is excluded. The removal principle gives $G_1$ without
coincidences at rank-$q$ points. Choose an open $O\supset\{x\in C_0:\rank B_{G_1}(x)=q\}$
such that $G_1$ separates every pair of $P$ meeting $\overline O$ with a positive
margin, which we protect from now on. On $C_0\setminus O$ the rank is at least
$q+1$ with a uniform margin.

\emph{The case $c\ge2$.} On $C_0\setminus O$ we have $d=\dim\ker B\le n-1$, and
\cref{prop:admissible-span} gives at least
$q+c-\frac{(n-1)(n-2)}2=n-1+c\ge n+1$ admissible value directions; with the
$n$ tangent directions the span in \eqref{eq:limit-columns} (with
$\Sigma=\mathcal U$ and $Q$ the pairs of $P$ with first point in $C_0\setminus O$) has
dimension at least $2n+1$. One more application of the removal principle
separates $P$.

\emph{The case $c=1$.} On $C_0\setminus O$ the second form is onto. At
exceptional points, \cref{prop:admissible-span} gives $n$ admissible value
directions and \cref{prop:exceptional} an admissible variation transverse
to $\Sigma=\mathcal E$, which is closed in $\mathcal U=\mathcal O$; for the pairs of $P$ with first
point in $C_0\setminus O$ the span in \eqref{eq:limit-columns} has dimension at least
$1+n+n$. The removal principle eliminates the exceptional coincidences; protect a neighbourhood $O_{\mathcal E}$ of the
exceptional points as before. On $C_0\setminus(O\cup O_{\mathcal E})$,
\cref{prop:admissible-span} gives $n+1$ admissible value directions, and a
final application of the removal principle separates $P$.
\end{proof}

\begin{rem}\label{rem:separation-axioms}
The proof uses the probe families only through: membership in a class
of phase-regular immersions with the same metric that is closed under
the construction; the leading columns in \eqref{eq:probes}, possibly
multiplied by one fixed smooth positive function; $a/\sigma\to0$; the error
bounds \eqref{eq:probe-errors} on a compact neighbourhood of $C_0$, with
global control of the responses away from the supports; and smallness in
a prescribed norm. It therefore applies to any class with such families.
\end{rem}

\begin{lem}[Baire separation]\label{lem:baire}
Let $M$ be a second-countable manifold, $\cX$ a Baire space, and
$v\mapsto F_v\colon M\to\R^N$ a family of maps such that $v\mapsto F_v|_K$ is
continuous in the uniform norm for every compact $K\subset M$. If for every
compact $P\subset(M\times M)\setminus\Delta$ the parameters whose maps separate $P$
are dense, then the parameters giving injective maps are dense.
\end{lem}

\begin{proof}
Let $K_j$ be a compact exhaustion, $d$ a metric for the topology, and
$P_j=\{(x,y)\in K_j^2:d(x,y)\ge1/j\}$. Separating $P_j$ is an open condition
(the minimum of $\abs{F_v(x)-F_v(y)}$ over $P_j$ is positive, or $P_j=\emptyset$)
and dense by hypothesis. The intersection over $j$ is dense, and its maps
are injective.
\end{proof}

\subsection{Embeddings with the same metric}

\begin{thm}\label{thm:embedding}
Let $n\ge3$, $N\ge s_n+1$, and let $F\colon M\to\R^N$ be a smooth
phase-regular immersion of a closed $n$-manifold. For every $\epsilon>0$ there
is a smooth phase-regular embedding $G$ with $\gamma(G)=\gamma(F)$ and
$\norm{G-F}_{C^2}<\epsilon$.
\end{thm}

\begin{proof}
$C^\infty(M,\R^N)$ is a Fr\'echet space and $\gamma$ is continuous, so
$\cY=\{G:\gamma(G)=\gamma(F)\}$ is closed, hence completely metrizable. By
\cref{lem:projector} there is $0<\rho<\epsilon$ such that every map in the
nonempty open set $\cX=\{G\in\cY:\norm{G-F}_{C^2}<\rho\}$ is phase regular;
$\cX$ is a Baire space. Every basic neighbourhood in $\cX$ contains a small
ball for some $C^r$ norm, $r\ge2$, within which \cref{lem:separation}
separates any compact off-diagonal pair set. By \cref{lem:baire} some
$G\in\cX$ is injective; being an injective immersion of a compact manifold,
it is an embedding.
\end{proof}

\begin{proof}[Proof of \cref{thm:A} for closed manifolds]
By \cref{cor:parallelizable-immersion} there is a phase-regular isometric
immersion into $B_{r/2}(p)$. \Cref{thm:embedding} with $N=s_n+1$ gives an
isometric embedding within $C^0$-distance $r/2$, hence into $B_r(p)$.
Connectedness is not used.
\end{proof}
\section{Stably parallelizable closed manifolds}\label{sec:stable}

For \cref{thm:B} the explicit model maps of \cref{sec:model} are replaced
by a partially free map produced from bundle data. We use the notation of
\cref{sec:partial}; all distributions are integrable and carry flat
structures. A \emph{foliation box} is a chart $\Omega\cong B^m\times B^d$ in which
the flat frame is $\partial_{\theta_1},\dots,\partial_{\theta_m}$ for the leaf coordinates
$\theta$; a \emph{linear leaf coordinate} is $\phi=\sum_\alpha c_\alpha\theta_\alpha$ with constant
$c\ne0$.

\subsection{Bundle-theoretic input}

\begin{lem}[Orthogonal transport and cancellation]\label{lem:transport}
\begin{enumerate}[label=(\alph*)]
\item A smooth homotopy $P_t$ of orthogonal projections in a trivial bundle
is covered by a smooth homotopy of orthogonal automorphisms $O_t$ with
$O_0=\Id$ and $P_tO_t=O_tP_0$.
\item If a manifold has the homotopy type of a CW complex of dimension
$d$, every stably trivial bundle of rank greater than $d$ over it is
trivial.
\end{enumerate}
\end{lem}

\begin{proof}
(a) Solve $\partial_tO_t=[\partial_tP_t,P_t]O_t$, $O_0=\Id$. The coefficient is
skew, so $O_t$ is orthogonal. Differentiating $P_t^2=P_t$ gives
$\partial_tP_t=[[\partial_tP_t,P_t],P_t]$, so $P_tO_t$ and $O_tP_0$ solve the same
linear equation. No compactness is needed.

(b) It suffices to cancel one trivial line. If $E\oplus\triv1\cong\triv{r+1}$ with
$r=\rank E>d$, the image of the last line gives $u\colon M\to S^r$ with
$E\cong u^\perp$. By cellular approximation \cite[Theorem~4.8]{Hatcher2002},
$u$ is nullhomotopic, since $S^r$ has no cells in dimensions $1,\dots,d$.
Make the homotopy smooth relative to its ends (approximate in the ambient
space and normalize) and apply (a) to $\Id-u_tu_t^*$.
\end{proof}

\begin{prop}[The hyperplane bundle]\label{prop:hyperplane-bundle}
Under the hypotheses of \cref{thm:B} there is a unit vector field $e$
such that, with $H=e^\perp$,
\[
 TM=H\oplus\R e,\qquad H\oplus\Sym^2H\cong\triv{s_n-1}.
\]
\end{prop}

\begin{proof}
Stable triviality orients every component $P$, and $\chi(P)=0$, so the
Euler class vanishes \cite[Corollary~11.12]{MilnorStasheff1974}; it is the
only obstruction to a section of the unit sphere bundle of $TP$ over the
$n$-dimensional base \cite[Proposition~3.22]{HatcherVB2017}. Symmetric
squares preserve stable triviality: if $E\oplus\triv a$ is trivial, then
$\Sym^2(E\oplus\triv a)\cong\Sym^2E\oplus aE\oplus\triv{s_a}$ is trivial, and adding
$\triv{a^2}$ trivializes $aE$. Hence $\Sym^2TM\cong\Sym^2H\oplus H\oplus\triv1$ is
stably trivial, so $H\oplus\Sym^2H$ is stably trivial of rank
$s_n-1>n$, and trivial by \cref{lem:transport}(b).
\end{proof}

\subsection{An h-principle for partially free maps}

\begin{lem}[Relative realization of partial jets]\label{lem:hprinciple}
Let $D$ be an integrable distribution of rank $m$ on a compact manifold $X$,
and $Q\ge m+s_m+1$. Let $J\colon D\oplus\Sym^2D\to X\times\R^Q$ be a monomorphism
and $f\colon X\to\R^Q$ a smooth map with $J=J_D(f)$ near a closed set
$K\supset\partial X$. Then there are a smooth $D$-free map $F$, equal to $f$ near $K$
and arbitrarily $C^0$-close to $f$, and a smooth homotopy of monomorphisms
from $J$ to $J_D(F)$, fixed near $K$. If the first component of $J$ is
$\dd_Df$, then $F$ can be chosen arbitrarily $C^1$-close to $f$.
\end{lem}

\begin{proof}
\emph{Full jets.} There is a torsion-free connection $\nabla$ on $TX$ with
$\nabla_{Y_\alpha}Y_\beta=0$ for all flat frames: locally take the coordinate
connection of a foliation box, and patch with a partition of unity. Both
conditions are affine and, because transition matrices of flat frames are
constant along leaves, independent of the frame. Then $J_D(f)$ is the
restriction of the full $2$-jet $(\dd f,\nabla^2f)$ to $D$ and $\Sym^2D$. Fix a
complement $TX=D\oplus C$. If $J=(j_1,j_2)$, the full formal jet
$(f,\ L,\ \Sigma)$ with $L=j_1\oplus\dd f|_C$ and $\Sigma=j_2$ on $\Sym^2D$, $\Sigma=\nabla^2f$ on
the components involving $C$, equals $j^2f$ near $K$.

\emph{Ampleness.} Let $\cR_1\subset J^1(X,\R^Q)$ be defined by injectivity of $L|_D$
and $\cR_2\subset J^2(X,\R^Q)$ by injectivity of the partial jet; both are
open. Consider a principal direction given by a covector $\zeta$. If
$\zeta|_D=0$, the variations $\zeta\otimes u$ and $\zeta^2\otimes u$ do not change the partial
jet, so the principal slices are empty or full. Otherwise choose a basis
$v_1,\dots,v_m$ of $D_x$ with $\zeta(v_i)=0$ for $i<m$ and $\zeta(v_m)=1$. The
variation $\zeta\otimes u$ changes only $L(v_m)$, and its forbidden values form an
affine subspace of codimension $Q-m+1$ (or everything); the variation
$\zeta^2\otimes u$ changes only the column $\Sigma(v_m,v_m)$, with forbidden set of
codimension $Q-m-s_m+1$ (or everything). Both codimensions are at least
two. The complement of an affine subspace of codimension at least two is
connected and its convex hull is the whole space; hence $\cR_1$ and $\cR_2$
are ample in the sense of convex integration
\cite[Chapter~VIII]{Spring1998}; see also
\cite[Definition~2.9 and Theorem~2.10]{MartinezAguinaga2026}.

\emph{Realization.} Open subsets of jet spaces satisfy the microfibration
hypotheses trivially. By the h-principle for open ample relations
\cite[Theorem~8.12, Lemma~8.13 and Proposition~8.20]{Spring1998}, applied
first to $\cR_1$, there is a homotopy $(f_t,L_t)$ in $\cR_1$, fixed near $K$, from
$(f,L)$ to $(f_1,\dd f_1)$ with $f_1$ $C^0$-close to $f$; by openness it can be
taken smooth in $t$. Let $j_t=L_t|_D$, $j_t^+=(j_t^*j_t)^{-1}j_t^*$, and solve
\begin{equation}\label{eq:jet-transport}
 \partial_tT_t=(\partial_tj_t)\,j_t^+\,T_t,\qquad T_0=\Id .
\end{equation}
Then $T_t$ is invertible and $T_tj_0=j_t$, since both sides solve the same
linear equation ($j_t^+j_t=\Id$); hence $T_tJ=(j_t,T_tj_2)$ is a monomorphism,
and $T_t=\Id$ near $K$. At $t=1$ the formal $2$-jet with lower part $j^1f_1$,
partial second part $T_1j_2$, and the actual Hessian on the remaining
components lies in $\cR_2$ and is holonomic near $K$. The second-order
h-principle with holonomic lower jet gives $F$, $C^1$-close to $f_1$ and
equal to $f$ near $K$, together with a homotopy in $\cR_2$; concatenation
gives the asserted homotopy of monomorphisms. If $j_1=\dd_Df$ from the
start, only this last step is needed. On a manifold with boundary all
steps take place in the interior, fixing a collar.
\end{proof}

\subsection{Supported metric additions}
The following local step is a leafwise, parametric version of the
G\"unther--Zergaenge construction for free maps; it is the only place
where the four extra dimensions are used.

\begin{lem}[Supported partial metric addition]\label{lem:addition}
Let $D$ have rank $m$, let $F$ be a smooth $D$-free map into $\R^Q$ with
$Q\ge m+s_m+5$, let $\Omega$ be a foliation box, $a$ a smooth function with
compact support in $\Omega$, and $\phi$ a linear leaf coordinate on $\Omega$. Then
there is a smooth $D$-free map $G$, equal to $F$ outside $\Omega$ and arbitrarily
$C^0$-close to $F$, with
\[
 \gamma_D(G)=\gamma_D(F)+a^4(\dd_D\phi)^2 .
\]
Moreover $G=F$ on every plaque of $\Omega$ on which $a$ vanishes identically.
\end{lem}

\begin{proof}
Take $\phi=\theta_1$ and write $\Omega$ as a leaf ball times a transverse ball, with
slightly larger nested boxes; $p$ denotes the transverse coordinates, and
all norms and operators below act on the leaf variables, uniformly in
$p$. Fix $0<\alpha<1$.

\emph{Normal frame.} The orthogonal complement of the partial jet of $F$
has rank at least $5$ on the closed box. Its orthogonal projection defines
a metric connection; parallel transport along the radial contraction of
the box gives five smooth orthonormal sections.

\emph{Approximate solutions.} The static finite formulas of
\cite[Sections~4.1--4.3, Satz~4.1, equations~(4.5)--(4.35) and
(4.40)--(4.83), Satz~4.4(i); Section~6.1, equations~(6.5)--(6.9)]{Zergaenge2016}
give, for every precision $k$ and small $\epsilon>0$, free maps $P_{\epsilon,k}$, equal
to $F$ outside an inner leaf support, with displacement $O(\epsilon)$ and
\[
 e=\gamma_D(F)+a^4\dd\theta_1^2-\gamma_D(P_{\epsilon,k}),\qquad
 \norm e_{C^{2,\alpha}}\le C_k\epsilon^{k-2}.
\]
These formulas consist of pairing systems, solved with the canonical
inverse $A(A^*A)^{-1}$, and periodic integrations, solved with the
zero-mean primitive, applied to a fixed periodic auxiliary map and a
fixed plane oscillator; the fast substitution $z=\rho(\theta_1/\epsilon)$ does not
depend on $p$. Hence all coefficients depend smoothly on $p$, and the
rank and Gram margins of the auxiliary periodic configurations are
uniform by compactness. The formulas remain smooth across zeros of $a$:
the first correction factors as $\widetilde u_2=aR$, because its pairing right
sides contain the factor $a$ and the canonical inverse is linear, so the
apparent quotient $\abs{\partial_z\widetilde u_2}^2/(2a^2)$ equals $\abs{\partial_zR}^2/2$; the later
systems use a fixed partition in $a^2$, dividing by $a$ only where $\abs a$
is bounded below. If $a(p,\cdot)\equiv0$, all oscillators, corrections, residuals
and right sides vanish by induction, and the canonical inverses map $0$
to $0$.

\emph{Exact correction.} The pairing inverse $E[P]$ is rational in the
first and second partial derivatives of $P$; the free Gram determinant
of $P_{\epsilon,k}$ is bounded below independently of small $\epsilon$, while leaf
derivatives of order $j$ cost $C_{j,k}\epsilon^{-j}$. Hence
$\norm{E[P_{\epsilon,k}]}_{C^{2,\alpha}}\le C_k\epsilon^{-b}$ with $b$ independent of $k$.
Let $\chi$ be a leaf cutoff equal to $1$ on the support of $e$. By the
supported correction theorem \cite[Theorem~2.12 and Sections~3.1--3.3,
(3.23)--(3.28)]{Zergaenge2017}, $e$ is removed by $\chi^2v$, where $v$ is the
unique small fixed point of a map $\Phi[P,\chi,e]$ on the leaf space
$C^{2,\alpha}$, provided
\begin{equation}\label{eq:addition-smallness}
 \norm{E[P]}_{2,\alpha}\norm{E[P](0,e)}_{2,\alpha}\le C_k\epsilon^{k-2-2b},\qquad
 \norm{\chi^2v}_{2,\alpha}\le C_k\epsilon^{k-2-b}
\end{equation}
are small. Choose $k$ with $k-2-2b>0$ and $k-2-b$ larger than the loss in
the freeness stability estimate \cite[Satz~4.4(i)]{Zergaenge2016}, then one
$\epsilon$ giving a strict contraction, uniformly in $p$, that preserves
freeness and meets the $C^0$ tolerance.

\emph{Parameter dependence.} Write the fixed-point equation as
$v(p)=\Phi(p,v(p))$ with common contraction constant $q<1$ on a convex
invariant ball. Then $\norm{v(p+h)-v(p)}\le(1-q)^{-1}\norm{\Phi(p+h,v(p))-\Phi(p,v(p))}$,
and the difference quotients $w_h$ satisfy $w_h=A_hw_h+b_h$ with
$A_h=\int_0^1D_v\Phi\bigl(p+h,v(p)+s(v(p+h)-v(p))\bigr)\,\dd s$, $\norm{A_h}\le q$, and
$b_h\to\partial_p\Phi$. Neumann series give
$\partial_pv=(I-D_v\Phi)^{-1}\partial_p\Phi$, continuously in $p$. At every higher order
the top derivative of $v$ appears only through $D_v\Phi$, so induction gives
smooth dependence on $p$ with values in leaf $C^{2,\alpha}$; higher leaf
regularity follows inductively from the Schauder and product estimates
\cite[Sections~3.2--3.3, (3.12)--(3.13) and (3.27)--(3.28)]{Zergaenge2017},
in which the highest leaf derivative again has the small coefficient.
Hence $G=P_{\epsilon,k}+\chi^2v$ is jointly smooth with the asserted metric. On a
plaque where $a\equiv0$ we have $P=F$ and $e=0$, so uniqueness gives $v=0$;
the nested supports allow extension by $F$ outside $\Omega$.
\end{proof}

\subsection{Relative partial metric realization}

\begin{prop}\label{prop:realization}
Let $\pi\colon X\to B$ be a surjective submersion of compact manifolds, either
both closed or with $\partial X=\pi^{-1}(\partial B)$, and let $D\subset\ker\dd\pi$ be an
integrable distribution of rank $m\ge1$ with a flat structure. Let
$Q\ge m+s_m+5$, $A\subset B$ closed with $\partial B\subset A$, and $h$ a positive partial
metric on $D$. Let $F_A$ be a smooth $D$-free map defined above a
neighbourhood of $A$ with $\gamma_D(F_A)=h$. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item there is a monomorphism $D\oplus\Sym^2D\to X\times\R^Q$ equal to $J_D(F_A)$
above a neighbourhood of $A$;
\item there is a smooth $D$-free map $F\colon X\to\R^Q$ with $\gamma_D(F)=h$, equal to
$F_A$ above a neighbourhood of $A$.
\end{enumerate}
\end{prop}

\begin{proof}
(ii)$\Rightarrow$(i) is clear. For the converse assume first $\emptyset\ne A\ne B$. Choose
neighbourhoods $V_0\Subset V_1\Subset V_2\Subset V_3$ of $A$ with $\overline V_3$ inside the
region where the monomorphism equals $J_D(F_A)$; cut $F_A$ off by a base
function equal to $1$ near $\overline V_3$ to get a global $f$, and apply
\cref{lem:hprinciple} relative to $\pi^{-1}(\overline V_3)$. The result is a free $H$
with $\gamma_D(H)=h$ over $\pi^{-1}(\overline V_3)$.

\emph{Positive deficit.} Choose $M_0\ge1$ with $\gamma_D(H)\le M_0h$, $0<\lambda_0<1$ with
$\lambda_0^2M_0<\frac12$, and $\beta_0=(1-\lambda_0^2)^{1/4}$. Let $\beta\colon B\to[0,\beta_0]$ vanish
near $\overline V_1$ and equal $\beta_0$ outside $V_2$, and put $\lambda=(1-\beta^4)^{1/2}$, both
pulled back to $X$. Since $D$ is vertical, $\lambda$ is constant along leaves, so
$H_s=\lambda H$ is free with $\gamma_D(H_s)=\lambda^2\gamma_D(H)$. Let
\begin{equation}\label{eq:deficit}
 \Delta=\frac{h-\lambda^2\gamma_D(H)}{\beta^4}\ \text{ on }\{\beta\ne0\},\qquad \Delta=h\ \text{ on }\{\beta=0\}.
\end{equation}
Where $\beta\ne\beta_0$ we are inside $V_2$, where $\gamma_D(H)=h$, so the numerator
equals $\beta^4h$; thus $\Delta$ is smooth. Where $\beta=\beta_0$ the numerator is at least
$h/2$. Hence $\Delta>0$ and $h-\gamma_D(H_s)=\beta^4\Delta$.

\emph{Fourth-power decomposition.} In a small foliation box choose
constant leaf covectors $\vartheta_i$ with $\sum_i\vartheta_i^2$ equal to $\Delta$ at the centre.
The forms $\vartheta_i^2$, $(\vartheta_i\pm\vartheta_j)^2$ span the symmetric forms; giving weight $\eta>0$
to each $(\vartheta_i\pm\vartheta_j)^2$ and $1-2\eta(m-1)>0$ to each $\vartheta_i^2$ represents the
centre value, and a fixed linear right inverse of the spanning map
represents nearby values with smooth positive coefficients $c_{\ell j}$
after shrinking the box. These covectors are $\dd_D\phi_{\ell j}$ for linear leaf
coordinates. With finitely many bumps $\psi_\ell$ in such boxes and
$S=\sum_\ell\psi_\ell^4>0$,
\[
 h-\gamma_D(H_s)=\sum_{\ell,j}a_{\ell j}^4(\dd_D\phi_{\ell j})^2,\qquad
 a_{\ell j}=\beta\psi_\ell S^{-1/4}c_{\ell j}^{1/4}.
\]
The amplitudes are smooth and vanish on $\pi^{-1}(\overline V_1)$. Apply
\cref{lem:addition} successively to these summands, each time to the free
output of the previous step. Every plaque lies in a fibre of $\pi$, so
plaques over $\{\beta=0\}$ are fixed; the final map is free, has partial
metric $h$, and equals $F_A$ over $V_0$.

If $A=\emptyset$, the source is closed; apply \cref{lem:hprinciple} to any $f$,
shrink the result by a constant so that $h-\gamma_D(H)>0$, and decompose and
add as above. If $A=B$ there is nothing to prove.
\end{proof}

\begin{prop}[A free normal]\label{prop:free-normal}
In the setting of \cref{prop:realization} with $X,B$ closed, a
monomorphism $(D\oplus\Sym^2D)\oplus\triv1\to X\times\R^Q$ yields a smooth $D$-free map $F$
with $\gamma_D(F)=h$ for any prescribed positive $h$, together with a smooth unit
vector field $\nu\perp\im J_D(F)$.
\end{prop}

\begin{proof}
Let $J$ be the restriction to $D\oplus\Sym^2D$; the projection of the last
column off $\im J$ is nowhere zero. \Cref{lem:hprinciple} gives a free $F_0$
and a homotopy of monomorphisms from $J$ to $J_D(F_0)$, and
\cref{lem:transport}(a), applied to the complementary projections, gives a
unit normal for $F_0$. To reach the metric $h$ through free maps, work on
$S^1\times X\to S^1\times B$ with the pulled-back distribution. Let $\chi\colon S^1\to[0,1]$
vanish near a closed arc and equal $1$ near a point $\theta_*$, and prescribe
$h_\theta=(1-\chi(\theta))\gamma_D(F_0)+\chi(\theta)h$. The constant family $F_0$ realizes $h_\theta$
near the arc, and $J_D(F_0)$ is a global formal extension. By
\cref{prop:realization} there is a jointly smooth free family $F_\theta$ with
$\gamma_D(F_\theta)=h_\theta$, equal to $F_0$ near the arc. Along an arc from the protected
region to $\theta_*$, orthogonal transport of the complements of the partial
jets carries the unit normal of $F_0$ to one of $F=F_{\theta_*}$.
\end{proof}

\subsection{Proof of \cref{thm:B}}
Let $e$ and $H$ be as in \cref{prop:hyperplane-bundle}. Finitely many
orthonormal local frames of $H$ and a partition $\sum\chi_i^2=1$ give an
isometric monomorphism $I_H\colon H\to\triv a$; put $W=I_H(H)$ and
$L(u+te)=(I_Hu,t)\in\R^{a+1}$, an isometric monomorphism of $TM$.

Fix $C\ge1$ and let $X_H=M\times(S^{2C-1})^a\to M$ carry the coefficient
distribution $D_W$ of rank $n-1$, with coefficient metric $h_W$. Then
$D_W\oplus\Sym^2D_W$ is the pullback of $W\oplus\Sym^2W\cong H\oplus\Sym^2H\cong\triv{s_n-1}$, so
$(D_W\oplus\Sym^2D_W)\oplus\triv1$ embeds in $\triv{s_n+4}$. Since
$s_n+4=(n-1)+s_{n-1}+5$, \cref{prop:free-normal} gives a $D_W$-free map
$F_H\colon X_H\to\R^{s_n+4}$ with $\gamma_{D_W}(F_H)=h_W$ and a unit free normal $\nu$.

Apply \cref{prop:wrapping} to the constant family $(F_H,\nu)$, with $K=0$,
and one more Hopf sphere for the line $\R e$. The resulting maps
$S_k\colon M\times(S^{2C-1})^{a+1}\to\R^{s_n+5}$ satisfy (a)--(c) of
\cref{prop:local-phases} for $L$ and $E=H$, because $D_W\oplus\R X_{a+1}=D_{L(TM)}$
and $h_W+1=h_{L(TM)}$; the margin is even bounded below. Hence
\cref{prop:local-phases} gives a phase-regular isometric immersion into an
arbitrarily small ball of $\R^{s_n+5}$, and \cref{thm:embedding} with
$N=s_n+5$ turns it into an embedding, as in the proof of \cref{thm:A}.
\qed
\section{Noncompact manifolds and boundary}\label{sec:noncompact}

\subsection{Weighted maps}
Let $M$ carry a countable uniform atlas, write $\Cb^j$ for the supremum
of chart derivatives through order $j$ and $\Cb^\infty=\bigcap_j\Cb^j$, and let
$\beta$ be a closed one-form with all $\Cb^j$ norms finite. For
$V\colon M\to\R^N$ put
\[
 D_iV=\partial_iV+\beta_iV,\qquad \gamma_\beta(V)_{ij}=\ip{D_iV}{D_jV},\qquad
 B^\beta_V=\Pi\,(D_iD_jV),
\]
where $\Pi$ projects off $\spanop(D_iV)$ when $\gamma_\beta(V)>0$; since $\beta$ is closed,
$D_iD_jV$ is symmetric. Weighted phase regularity and margins are defined
with $B^\beta$ in place of $B$.

\begin{prop}[Weighted correction and probes]\label{prop:weighted}
\begin{enumerate}[label=(\alph*)]
\item If $a>0$ satisfies $\dd\log a=\beta$ on an open set, then there
\begin{equation}\label{eq:gauge}
 \dd(aV)=a\,DV,\qquad \gamma(aV)=a^2\gamma_\beta(V),\qquad B_{aV}=a\,B^\beta_V .
\end{equation}
\item \Cref{lem:increment,lem:iteration} and \cref{prop:repair} hold for
$\gamma_\beta,B^\beta$ in place of $\gamma,B$, with constants depending in addition
on finitely many $\Cb^j$ norms of $\beta$.
\item \Cref{prop:probes} holds for $\gamma_\beta,B^\beta$, for finite lists of compactly
supported normal oscillations, with all estimates in global $\Cb$ norms;
for prescribed $\Cb^r$-closeness the iteration starts at a stage
$k\ge\max(8,2r)$.
\end{enumerate}
\end{prop}

\begin{proof}
(a) is the product rule $\dd(aV)=a(\dd V+V\dd\log a)$ applied once and twice;
the tangent spaces of $aV$ are spanned by the $D_iV$.

(b) On each chart ball choose $a_i>0$ with $\dd\log a_i=\beta$ and $a_i=1$ at
the centre; the bounds on $\beta$ give uniform bounds on $a_i^{\pm1}$ and all
their derivatives. By (a), $V\mapsto a_iV$ transforms all weighted quantities
on the chart into unweighted ones with uniformly comparable norms,
ellipticity constants and margins. Alternatively, with $u_i=\ip{D_iV}Z$,
$Z=DV(\gamma_\beta^{-1}u)+v$ and $D_iD_jV=\widetilde\Gamma^k_{ij}D_kV+B^\beta_{ij}$,
\[
 \gamma_\beta(V+Z)=\gamma_\beta(V)+L_{\beta,V}Z+\gamma_\beta(Z),\quad
 (L_{\beta,V}Z)_{ij}=\partial_iu_j+\partial_ju_i+2(\beta_iu_j+\beta_ju_i)-2\widetilde\Gamma^k_{ij}u_k-2\ip{B^\beta_{ij}}v,
\]
which differs from the unweighted operator only by terms of order zero
in $u$. Hence \cref{lem:modes,lem:increment} hold verbatim. In the
iteration we use the true weighted defect,
\[
 (\delta')^2(H'-S_\ell h_0)=\delta^2(H-S_\ell H)-E-\Cross_\beta(V-S_\ell V,U),
\]
with $\Cross_\beta(A,U)_{ij}=\ip{D_iA}{D_jU}+\ip{D_jA}{D_iU}$; the bounded
coefficients of $\beta$ leave all exponents unchanged, and no commutation of
$D$ with smoothing is needed. All constructions are local, so their
locally finite sums define global maps.

(c) The probe construction has the same even mean, since $\beta$ does not
depend on $u$. For solutions with fixed $\gamma_\beta(V)=h$, the identity
$\ip{D_iD_jV}{D_lV}=\frac12(\partial_ih_{jl}+\partial_jh_{il}-\partial_lh_{ij})+\beta_ih_{jl}+\beta_jh_{il}-\beta_lh_{ij}$
shows that $\widetilde\Gamma$ depends only on $h$ and $\beta$, so the weighted Gauss
formula $B^\beta=D^2V-\widetilde\Gamma DV$ holds and the $u$-derivatives of all terms of
first order in $V$ are $O(t^k)=o(\sigma)$. The remaining estimates are those
of \cref{prop:probes} in global seminorms.
\end{proof}

\subsection{Conformal normalization}

\begin{prop}\label{prop:normalization}
Let $M$ be a parallelizable manifold without boundary and $g$ a smooth
metric. There is $a\colon M\to(0,1)$, tending to $0$ off compact sets, such
that $h=a^{-2}g$ and $\beta=\dd\log a$ satisfy: $h$ is complete with positive
injectivity radius and bounded covariant derivatives of its curvature;
$h$ has a global orthonormal coframe with bounded covariant derivatives of
all orders; and $\beta$ has bounded covariant derivatives of all orders.
\end{prop}

\begin{proof}
Normalize a global coframe to a $g$-orthonormal one, $\omega$, and write
$h=e^{2u}g$, $a=e^{-u}$, $\theta=e^u\omega$. The scaling theorem
\cite[Theorem~4.1, Definitions~2.2 and~2.9]{MN2015} controls any countable
list of quantities bounded by expressions
$e^{-\alpha u(x)}P_x(u,\abs{\nabla_gu},\dots,\abs{\nabla^k_gu})$ with $\alpha>0$, together with
their versions on neighbouring annuli of an exhaustion; each is
controlled off a compact set and bounded on it by continuity. Curvature
quantities are of this form \cite[Example~2.3]{MN2015}, and placing the
inverse convexity radius first gives completeness and positive injectivity
radius \cite[Theorem~3.8 and the proof of Theorem~1.8]{MN2015}. For the
coframe, the conformal formula
$\nabla^h_XY=\nabla^g_XY+\dd u(X)Y+\dd u(Y)X-g(X,Y)\operatorname{grad}_gu$ gives
$(\nabla^h_i\theta)_j=e^u\bigl((\nabla^g_i\omega)_j-u_j\omega_i+g_{ij}\ip{\dd u}\omega_g\bigr)$, and by induction
\[
 \abs{(\nabla^h)^r\theta}_h\le e^{-ru}P_{r,x}(j^r_gu)\ (r\ge1),\qquad
 \abs{(\nabla^h)^r\dd u}_h\le e^{-(r+1)u}Q_{r,x}(j^{r+1}_gu),
\]
so these quantities are admissible as well. Choosing $u$ above a positive
proper exhaustion gives $a<1$ and $a\to0$ at infinity.
\end{proof}

\subsection{Bounded initial realizations}

\begin{prop}\label{prop:bounded-initial}
In the situation of \cref{prop:normalization}, let the uniform atlases be
built from normal charts of $h$. There are arbitrarily large $T$ and maps
$V_0\in\Cb^\infty(M,\R^{s_n+1})$, with respect to the atlas of $h$-radius $T^{-1}$,
such that
\[
 \gamma_\beta(V_0)=T^2h,\qquad 2<\abs{V_0}<C_V,
\]
with $C_V$ independent of $T$, and for each such $T$ the weighted second form
of $V_0$ has a positive uniform phase margin in these charts.
\end{prop}

\begin{proof}
Bounded geometry gives normal charts with uniform metric and transition
bounds, and covers of bounded overlap at every small scale
\cite[Theorem~2.5 and Propositions~3.2--3.3]{Schick2001}; the bounded
covariant derivatives of $\theta$ and $\beta$ give coordinate bounds. Run the
construction of \cref{prop:local-phases} with the coframe $\theta$ and the maps
$S_k$ of \cref{cor:model}; local finiteness keeps the coloured sums
smooth, and the colouring number is uniform. Translate by a fixed $v_0$
with $\abs{v_0}>\sup_k\norm{S_k}_{C^0}+3$, so that $H=v_0+S_k(z_1,\dots,z_n)$ has
$3<\abs H<C_0$ independently of $k,K,T$. In the charts of radius $T^{-1}$ all
coefficients of $\beta$ and their derivatives are $O(T^{-1})$, so the extra
terms $\beta H$ in the first columns, and the corresponding second-column
terms, satisfy the bounds of that proof:
\[
 \norm{\gamma_\beta(H)-T^2h}_{\Cb^j}\le C_jk^j(K^{-1}+K/T)+C_{j,R}k^{-R},
\]
and the second-form comparison error is $O(k(K^{-1}+K/T))$. With the same
choices $K=k^a$, $T=k^{2a}$, \cref{prop:weighted}(b) gives an exact $V_0$ within
$k^{-2}$ of $H$ in $\Cb^2$, preserving the margin and the value bounds. For
fixed $k$ all global norms are finite, and $T\to\infty$ as $k\to\infty$.
\end{proof}

\subsection{Separation and properness}

\begin{lem}\label{lem:weighted-separation}
Let $n\ge3$, $N\ge s_n+1$, let $V\in\Cb^\infty$ have uniformly positive weighted
metric and weighted phase margin, and let $a_1>0$ be smooth and bounded
with $\dd\log a_1=\beta$. For every compact $P\subset(M\times M)\setminus\Delta$, $r\ge2$ and
$\epsilon>0$ there is $V'\in\Cb^\infty$ with $\gamma_\beta(V')=\gamma_\beta(V)$ and $\norm{V'-V}_{\Cb^r}<\epsilon$
such that $a_1V'$ separates $P$; for small $\epsilon$ the uniform weighted phase
margin persists.
\end{lem}

\begin{proof}
Consider the class of maps $a_1V''$ with $V''\in\Cb^\infty$, $\gamma_\beta(V'')=\gamma_\beta(V)$ and
a positive uniform weighted margin. By \eqref{eq:gauge}, weighted probe
families (\cref{prop:weighted}(c)) for $V''$ give exact-metric families for
$a_1V''$ whose leading second-form and value columns are multiplied by the
same positive factor $a_1(x)$; on a compact neighbourhood of the
projections of $P$, $a_1$ is bounded above and below with bounded
derivatives, and responses away from the supports are bounded by the
global errors times $\sup a_1$. By \cref{rem:separation-axioms} the proof of
\cref{lem:separation} applies, with closeness order at least $\max(r,3)$.
\end{proof}

\begin{thm}\label{thm:noncompact}
Let $M$ be a parallelizable $n$-manifold without boundary, $n\ge3$, and $g$
any smooth metric. For every $p\in\R^{s_n+1}$ and $R>0$ there is a smooth
phase-regular isometric embedding $F\colon(M,g)\to B_R(p)$. If $M$ is
noncompact, $F$ can be chosen with $F(x)\ne p$, $F(x)\to p$ as $x$ leaves
compact sets, and $F$ proper into $\R^{s_n+1}\setminus\{p\}$.
\end{thm}

\begin{proof}
We may take $p=0$ and $M\ne\emptyset$. Let $a,h,\beta$ be as in
\cref{prop:normalization} and $V_0$, $T$, $C_V$ as in
\cref{prop:bounded-initial}, with $T$ chosen so that $(C_V+1)/T<R$. Put
$a_1=a/T$; then $\dd\log a_1=\beta$ and $\gamma(a_1V_0)=g$ by \eqref{eq:gauge}.

On the fixed atlas, $\mathcal F=\Cb^\infty(M,\R^{s_n+1})$ is a Fr\'echet space: a
sequence that is Cauchy in every $\Cb^j$ has uniform chartwise limits of
all derivatives, defining a smooth map with finite norms. Since $\gamma_\beta$ is
continuous, $\cY=\{V:\gamma_\beta(V)=T^2h\}$ is closed. Choose $\epsilon_0>0$ such that
$\cX=\{V\in\cY:\norm{V-V_0}_{\Cb^2}<\epsilon_0\}$ consists of maps with a uniform positive
weighted margin and $1<\abs V<C_V+1$; $\cX$ is a Baire space. Every basic
neighbourhood in $\cX$ contains a small $\Cb^r$ ball, within which
\cref{lem:weighted-separation} separates any compact off-diagonal pair set.
Multiplication by $a_1$ is continuous in the uniform norm on compacts, so
\cref{lem:baire} gives $V_\infty\in\cX$ with $F=a_1V_\infty$ injective. Then $F$ is an
isometric immersion, phase regular since $B_F=a_1B^\beta_{V_\infty}$, and
\[
 a(x)/T<\abs{F(x)}<(C_V+1)\,a(x)/T<R .
\]
Thus $F$ avoids $0$ and tends to $0$ at infinity. The preimage of a compact
set at distance $\eta>0$ from $0$ is closed in the compact set
$\{a\ge T\eta/(C_V+1)\}$, so $F$ is proper into $\R^{s_n+1}\setminus\{0\}$; a proper
injective immersion is an embedding. If $M$ is compact, injectivity
suffices. Pairs on different components are included throughout.
\end{proof}

\subsection{Boundary and stable triviality}

\begin{cor}\label{cor:boundary}
\Cref{thm:A} holds for parallelizable manifolds with smooth boundary and
metrics smooth up to the boundary; the embedding extends isometrically
across an exterior collar.
\end{cor}

\begin{proof}
In a collar of $\partial M$ inside the double, extend the frame and the metric
locally and patch with a locally finite partition of unity;
independence and positivity persist near each boundary point. Choose a
locally finite cover $U_i$ and widths $w_i>0$ on which both hold for
$-2w_i<t\le0$, and set $w=\sum_i\eta_iw_i$ for a subordinate partition $\eta_i$; at each
point $w$ is at most the largest active $w_i$. Adjoining
$\{(x,t):-w(x)<t<0\}$ gives a parallelizable manifold without boundary with
an extended metric. Apply \cref{thm:noncompact} and restrict.
\end{proof}

\begin{prop}\label{prop:open-cancellation}
If every component of an $n$-manifold is noncompact, every stably trivial
bundle of rank at least $n$ over it is trivial. In particular stable
parallelizability implies parallelizability.
\end{prop}

\begin{proof}
A connected noncompact $n$-manifold deformation retracts onto an
$(n-1)$-dimensional CW complex \cite[Theorem~0.1]{PutmanSpines}. Apply
\cref{lem:transport}(b) on each component; components are open.
\end{proof}

\begin{proof}[Completion of the proofs of \cref{thm:A} and \cref{cor:C}]
\Cref{thm:A} follows from \cref{thm:noncompact} for manifolds without
boundary and from \cref{cor:boundary} in general. Under the hypotheses of
\cref{cor:C}, \cref{prop:open-cancellation} shows that $TM$ is trivial, and
\cref{thm:noncompact} applies.
\end{proof}

\section*{Acknowledgements}
Generative AI was used in developing the proofs.



\end{document}